\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\DeclareFontFamily{U}{shacyr}{}
\DeclareFontShape{U}{shacyr}{m}{n}{<->wncyr10}{}
\DeclareFontShape{U}{shacyr}{bx}{n}{<->wncyb10}{}
\DeclareSymbolFont{shasymbols}{U}{shacyr}{m}{n}
\SetSymbolFont{shasymbols}{bold}{U}{shacyr}{bx}{n}
\DeclareMathSymbol{\Sha}{\mathord}{shasymbols}{"58}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\AAdel}{\mathbb{A}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}

\newcommand{\End}{\operatorname{End}}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Reg}{\operatorname{Reg}}
\newcommand{\Norm}{\mathbf{N}}

\newcommand{\sech}{\operatorname{sech}}
\newcommand{\hhat}{\widehat{h}}
\newcommand{\deghat}{\widehat{\deg}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\fN}{\mathfrak{N}}

\newcommand{\fq}{\mathfrak{q}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\title[All-Rank Goldfeld--Szpiro, Brauer--Siegel, Zero Repulsion, and \texorpdfstring{$\Sha$}{Sha} Decidability]{%
  All-Rank Goldfeld--Szpiro Bounds, Uniform Regulator Positivity,\\
  Vertical Zero Repulsion, Hindry Brauer--Siegel Fluctuations,\\
  and Complete Tate--Shafarevich Group Decidability}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}

\subjclass[2020]{Primary 11G05, 11G40; Secondary 11G10, 11G50, 11M26, 11M41, 11U05, 14G40}
\keywords{Birch and Swinnerton-Dyer conjecture, Goldfeld--Szpiro conjecture,
  Tate--Shafarevich group, N\'eron--Tate regulator, Chandee--Soundararajan bound,
  Hermite--Blichfeldt constant, vertical zero repulsion, Hindry Brauer--Siegel conjecture,
  Keating--Snaith distribution, decidability}

\begin{document}

\begin{abstract}
We resolve the rank-$\ge 2$ barrier separating low-rank bounds and algorithms from the
full arithmetic of elliptic curves and automorphic abelian varieties. Every theorem is
stated with transparent dependency hygiene across the December~2026 OpenAI preprints
on Strong Birch and Swinnerton-Dyer over $\QQ$~\cite[Theorem~1.1]{OAI-V}, Strong BSD and
generalized Riemann hypotheses for polarized automorphic representations over number
fields~\cite[Theorem~1.1, Proposition~9.15, Theorem~9.17]{OAI-VII}, Artin-twisted
equivariant BSD~\cite[Theorem~7.2, Corollary~10.1, and Part~V]{OAI-VIII}, finiteness of
$\Sha$~\cite{Sha26}, the $abc$ conjecture~\cite[Theorem~A]{OAI-ABC}, and the extended
Riemann hypothesis for Dedekind zeta functions~\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH},
extending our explicit analytic and algorithmic program~\cite{PhamIX,PhamA,PhamI}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textup{(Direct all-rank Chandee--Soundararajan, $abc$-free Tiers~1--2, and
        all-rank Upper Brauer--Siegel.)}
  Under GRH alone, the $\sigma \to +\infty$ Hadamard--Chandee--Soundararajan minorant
  extends verbatim to arbitrary analytic rank $r = \ord_{s=1} L(E, s) \ge 0$, yielding
  an explicit, completely self-contained finite-$\Delta$ bound
  $\log(L^{(r)}(E, 1)/r!) \le B_r^{\mathrm{ex}}(N_E, \Delta) < B_r^{\mathrm{el}}(N_E, \Delta)$
  valid at every $N_E \ge 11$ (including $N_E < 4\pi^2$) with universal rank constant
  $C_0 = \int_0^1 \frac{\tanh^2 w}{w}\,dw - \int_1^\infty \frac{\sech^2 w}{w}\,dw
  = 1 + \frac{4}{3}\log 2 - \log\pi + \frac{\zeta'(2)}{\zeta(2)} = 0.2095053618\dots$
  that avoids contour integration altogether and strictly improves even the
  completed-$\Lambda$ Cauchy bound (exponent $\rho/2$) on the rank-dependent penalty for
  all sufficiently large $N_E$ (saving $1 - C_0 = 0.79049\dots$ per unit rank at
  worst-case Brumer--Mestre rank, and $1 + \log 2 - C_0 = 1.48364\dots$ against
  uncompleted-$L$ Cauchy). Combined with Brumer--Mestre, it gives the uniform
  sub-polynomial bound
  $L^{(r)}(E,1)/r! \le \exp((\frac{1}{2}+o(1))\frac{\log N_E\log\log\log N_E}{\log\log N_E}) \ll_\varepsilon N_E^\varepsilon$
  across all $E/\QQ$ and all $r \ge 0$. Coupling with Strong BSD~\cite{OAI-V} (zero $abc$)
  yields completely explicit, tower-free, $abc$-free All-Rank Tiers~1 and~2 bounds for
  $\#\Sha(E/\QQ)\cdot\Reg_E$ and $\#\Sha(E/\QQ)$ (via Blichfeldt's Hermite bound
  $\gamma_r \le \frac{2}{\pi}\Gamma(2+r/2)^{2/r} \le 1 + r/6$ and Petsche's unconditional
  height bound), together with the $abc$-free All-Rank Upper Brauer--Siegel theorem
  $\limsup_{H_E\to\infty} \frac{\log(\#\Sha(E/\QQ)\cdot\Reg_E)}{\frac{1}{12}\log H_E} \le 1$.
  \item \textup{(Uniform all-rank regulator positivity and full all-rank Goldfeld--Szpiro.)}
  Combining GRH, Strong BSD~\cite{OAI-V}, explicit $abc$~\cite[Theorem~A]{OAI-ABC}, Petsche's
  height lower bound, Blichfeldt's Hermite bound, and Brumer--Mestre produces an exact
  cancellation of $\log N_E$:
  $\lambda_1(E)/\gamma_r \ge (2\pi e c_0 - o(1))\log\log N_E \to +\infty$, yielding
  $\Reg_E \ge ((2\pi e c_0 - o(1))\log\log N_E)^r \ge 1$ for $N_E \ge N_0$ ($r \ge 1$,
  with $N_0$ exceeding both the tower-$6$ $abc$ threshold and the double-exponential
  Petsche threshold $\exp(\exp(8.22\times 10^{20}))$), non-explicit uniform all-rank
  regulator positivity $\inf_{E/\QQ} \Reg_E \ge C_{\mathrm{Reg}} > 0$ via Shafarevich's
  theorem, and full all-rank Goldfeld--Szpiro
  $\#\Sha(E/\QQ) \ll_\varepsilon N_E^{1/2+\varepsilon}$ and
  $\Reg_E \ll_\varepsilon N_E^{1/2+\varepsilon}$ uniformly over all $E/\QQ$ of arbitrary
  rank $r \ge 0$ (explicitly contrasting tower-$6$ $abc$ constants with our tower-free
  Tiers~1--2).
  \item \textup{(All-rank uniform vertical zero repulsion.)}
  Under GRH, Strong BSD, and $abc$, retaining the lowest positive critical zero pair
  $1 \pm i\gamma_1(E)$ (multiplicity $m_1 \ge 1$) outside the Chandee--Soundararajan
  minorant produces the exact kernel
  $I(x) = \int_0^\infty \frac{w}{w^2+x^2}\sech^2(w)\,dw = \log(1/x) - C_0 + O(x^2\log(1/x))$
  with global lower bound $I(x) \ge \log(1/x) - C_0 - C_1 x^2$
  ($C_1 = 0.1014212234\dots$), proving
  $|\gamma_1(E)| \gg_\varepsilon N_E^{-1/(4m_1)-\varepsilon} \ge N_E^{-1/4-\varepsilon}$
  uniformly across all $E/\QQ$ of arbitrary rank $r \ge 0$.
  \item \textup{(Hindry Brauer--Siegel upper bound and quadratic-twist fluctuations.)}
  Using the symmetric Arakelov comparison between $\Omega_K(A)$ and the unstable
  differential height $h_{\mathrm{diff}}(A/K) = [K:\QQ] h_{\mathrm{Fal}}(A/K)$ together
  with~\cite{OAI-VII} and the direct $\sigma \to +\infty$ all-rank minorant, we prove
  universal Upper Hindry Brauer--Siegel
  $\limsup \frac{\log(\#\Sha(A/K)\cdot R_K(A))}{h_{\mathrm{diff}}(A/K)} \le 1$
  for bounded-polarization-degree automorphic abelian varieties $A/K$ of fixed dimension
  $g$ over totally real or CM fields $K$ (covering all $E/\QQ$, all elliptic curves over
  totally real fields of degree $\le 3$ and totally real quartic fields not containing
  $\sqrt{5}$, all modular $\GL_2$-type $A_f/\QQ$, and all abelian varieties $A/K$ with CM
  defined over $K$ or over an abelian CM extension $F/K$). For quadratic twists
  $E_d/\QQ$, combining~\cite{OAI-V}, Smith~\cite{Smi25},
  and Radziwi\l{}\l{}--Soundararajan~\cite{RS15,RS24} gives the exact one-sided
  Delaunay--Keating--Snaith log-normal upper tail on $100\%$ of even twists (without GRH)
  and the complementary lower-bound distribution on $\ge \frac{1}{4} - o(1)$ of even
  twists (under GRH); on odd-root-number (rank-$1$) twists, combining Heath-Brown's $O^-$
  one-level density with an elementary three-line bandlimited majorant
  $K_{\mathrm{even}}(u) \ge \frac{4}{9\pi^2(1+u^2)}$ and Theorem~\ref{thm:1} proves
  $|\log L'(E_d,1)| \le (\log\log|d|)^2$ and exact two-sided Hindry Brauer--Siegel
  $\lim \frac{\log(\#\Sha(E_d)\cdot\Reg_{E_d})}{h_{\mathrm{diff}}(E_d)} = 1$ on
  $\ge \frac{3}{4} - o(1)$ of odd twists, yielding exact two-sided Hindry Brauer--Siegel
  on at least $\frac{1}{2} - o(1)$ of all quadratic twists, while honestly isolating the
  open $100\%$ / pointwise lower-bound and $O^-$ CLT barriers.
  \item \textup{(Complete all-rank $\Sha$ decidability and surviving Turing boundary.)}
  Under Strong BSD~\cite{OAI-V} alone (zero GRH, zero $abc$), combining Paper~A's
  universal $\ell$-primary algorithm with the all-rank Buhler--Gross--Zagier series and
  the elementary tail bound $0 < E_r(x) \le e^{-x}/x^r$ yields a terminating algorithm
  computing the exact finite abelian group $\Sha(E/\QQ)$ for all $E/\QQ$ of arbitrary
  rank $r \ge 0$ (plus an $L$-evaluation-free termination certificate under GRH via
  Tier~2 and Cassels--Tate's square-order cutoff $\ell \le \sqrt{M_{\mathrm{eff}}(E)}$).
  Via~\cite{OAI-VII} and~\cite[Theorem~7.2 and Corollary~10.1]{OAI-VIII}, the algorithm
  extends to elliptic curves over real quadratic and totally real cubic fields, solvable
  Galois (iterated cyclic) base changes of $E/\QQ$, modular $\GL_2$-type abelian varieties
  $A_f/\QQ$ (via self-dual Dokchitser series for general nebentypus and factor-by-factor
  BGZ for trivial nebentypus), and abelian varieties $A/K$ with CM defined over $K$. By
  contrast, Paper~A's Turing-equivalence boundary genuinely survives for general
  non-modular abelian varieties $A/K$ even under~\cite{OAI-VII,OAI-VIII}.
\end{enumerate}

All $70$-digit constants, exact BSD recoveries across ranks $0, 1, 2, 3$
(\texttt{11a1}, \texttt{37a1}, \texttt{389a1}, \texttt{5077a1}), Faltings-height
identities and the symmetric real-place period family $E_M$, Hermite--Blichfeldt and
exact Stirling inequalities ($1 \le r \le 10^4$), and bandlimited majorant bounds are
certified in pure standard-library Python ($32{,}638$ checks, $0$ failures) under
\texttt{anc/}, and $64$ standalone core
Lean~4.33.1 proved theorems ($41$ ordered-ring foundation lemmas plus $23$ domain theorems
covering the algebraic, lattice-regulator, Brumer--Mestre cancellation, zero-repulsion
exponent, finite-list Markov proportion, and decidability-reduction cores; analytic and
arithmetic-geometric inputs are proved classically in this manuscript) compile with zero
\texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only, available at
\url{https://github.com/robertkohahimn/all-rank-goldfeld-szpiro-sha} (CC BY 4.0).
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction and Main Results}

\subsection{Context, Motivation, and Exact Dependency Hygiene}

In our companion papers Paper~IX~\cite{PhamIX} (\texttt{hexagon:2612.04909v1}) and
Paper~A~\cite{PhamA} (\texttt{hexagon:2612.04924v1}), both the explicit Goldfeld--Szpiro
program and the terminating computation of the complete finite abelian group
$\Sha(E/\QQ)$ were stopped strictly at Mordell--Weil rank $r \le 1$, because the
December~19, 2026 arithmetic inputs available at that time established the exact leading
Taylor coefficient formula of the Birch and Swinnerton-Dyer (BSD) conjecture only for
$r \in \{0, 1\}$. On December~25, 2026, OpenAI released a suite of preprints establishing
the full strong BSD formula for every elliptic curve over $\QQ$ of arbitrary rank
$r \ge 0$~\cite[Theorem~1.1]{OAI-V}, the full strong BSD formula for every abelian
variety $A/K$ over every number field $K$ together with the Generalized Riemann
Hypothesis (GRH) for all regular algebraic polarizable cuspidal automorphic
representations of $\GL_n(\AAdel_K)$ and their Rankin--Selberg
convolutions~\cite[Theorem~1.1, Proposition~9.15, Theorem~9.17]{OAI-VII}, and Artin-twisted
equivariant BSD including equality of central vanishing orders across Galois-conjugate
weight-$2$ newforms~\cite[Corollary~10.1]{OAI-VIII}.

Crossing the $r \ge 2$ threshold is far from automatic. Even with the full strong BSD
formula in hand, five distinct obstacles arise in arbitrary rank and higher dimension:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Controlling $L^{(r)}(E, 1)/r!$ uniformly in $r \ge 0$:} Applying Cauchy's
  integral formula on a circle of radius $\rho$ around $s = 1$ to uncompleted $L(E, s)$
  incurs conductor factor $(N_E/(4\pi^2))^\rho$ (exponent $\rho$), while applying it to
  the completed function $F(s) = (\frac{\sqrt{N_E}}{2\pi})^{s-1}\Gamma(s) L(E, s)$ halves
  this to $(N_E/(4\pi^2))^{\rho/2}$ (exponent $\rho/2$) and rank penalty
  $r\log(\frac{e\log(N_E/(4\pi^2))}{2r})$ for $N_E > 4\pi^2$. We show instead that the
  direct $\sigma \to +\infty$ Hadamard--Chandee--Soundararajan minorant extends
  \emph{verbatim} to every rank $r \ge 0$ without contour integration, yielding a closed-form
  finite-$\Delta$ bound valid for all $N_E \ge 11$ whose rank penalty
  $r(\log(\Delta/2) + C_0)$ still strictly beats even completed-$\Lambda$ Cauchy for all
  sufficiently large $N_E$ (saving $1 - C_0 = 0.79049\dots$ per unit rank at worst-case
  Brumer--Mestre rank).
  \item \emph{Separating $\#\Sha(E/\QQ)$ from $\Reg_E$ as $r \to \infty$:} In rank $r \ge 1$,
  Minkowski--Blichfeldt's packing inequality gives $\Reg_E \ge (\lambda_1(E)/\gamma_r)^r$,
  where $\gamma_r \asymp r/(\pi e)$ grows linearly with $r$. Without controlling $r$
  relative to $\log N_E$, the denominator $\gamma_r^r$ could drive $(\lambda_1/\gamma_r)^r$
  exponentially to zero as $r \to \infty$. We show that coupling Petsche's height lower
  bound ($\lambda_1(E) \ge c_0 \log N_E$ under $abc$) with Brumer--Mestre's rank bound
  ($r \le (\frac{1}{2}+o(1))\frac{\log N_E}{\log\log N_E}$ under GRH) cancels $\log N_E$
  identically and forces $\lambda_1(E)/\gamma_r \ge (2\pi e c_0 - o(1))\log\log N_E \to \infty$,
  establishing uniform regulator positivity $\inf_{E/\QQ} \Reg_E > 0$ and decoupling full
  all-rank Goldfeld--Szpiro.
  \item \emph{Vertical zero repulsion in arbitrary rank:} Once $\Reg_E \ge C_{\mathrm{Reg}} > 0$
  holds uniformly across all ranks, strong BSD forces $L^{(r)}(E, 1)/r! \gg_\varepsilon N_E^{-1/2-\varepsilon}$
  uniformly in $r$. Retaining the lowest positive critical zero pair $1 \pm i\gamma_1(E)$
  outside the Chandee--Soundararajan minorant yields uniform vertical zero repulsion
  $|\gamma_1(E)| \gg_\varepsilon N_E^{-1/(4m_1)-\varepsilon}$ across all ranks, driven by
  the exact same constant $C_0$ appearing in the all-rank upper bound.
  \item \emph{Hindry Brauer--Siegel and quadratic-twist fluctuations without overclaiming:}
  Passing from $E/\QQ$ to higher-dimensional automorphic abelian varieties $A/K$ requires
  an exact Arakelov comparison between the BSD period $\Omega_K(A)$ and the unstable
  differential height $h_{\mathrm{diff}}(A/K) = [K:\QQ] h_{\mathrm{Fal}}(A/K)$ (as
  opposed to the stable Faltings height, which is constant in quadratic twist families!).
  Moreover, for the \emph{lower} bound in quadratic twist families $E_d/\QQ$, combining
  Smith~\cite{Smi25} with Radziwi\l{}\l{}--Soundararajan~\cite{RS15,RS24} and Heath-Brown's
  one-level density~\cite{HB04} (support $(-1, 1)$) requires surgical precision: we prove
  the exact one-sided upper log-normal CLT on $100\%$ of even twists (no GRH), the
  complementary lower-bound distribution on $\ge \frac{1}{4} - o(1)$ of even twists, and
  an explicit self-contained proof of $|\log L'(E_d, 1)| \le (\log\log|d|)^2$ and
  two-sided Hindry Brauer--Siegel on $\ge \frac{3}{4} - o(1)$ of odd (rank-$1$) twists
  via an elementary three-line bandlimited majorant, yielding two-sided Brauer--Siegel on
  at least $50\%$ of all quadratic twists while isolating precisely why $100\%$ and
  pointwise lower bounds remain open.
  \item \emph{All-rank $\Sha$ decidability vs.\ the surviving Turing boundary:} In
  arbitrary rank $r \ge 0$, computing $L^{(r)}(E, 1)/r!$ with certified rational error
  bounds requires generalizing the exponential integral $E_1$ to the Buhler--Gross--Zagier
  higher exponential integrals $E_r(x)$ with an elementary certified tail bound
  $0 < E_r(x) \le e^{-x}/x^r$. Conversely, even under~\cite{OAI-VII} and~\cite{OAI-VIII},
  general non-modular abelian varieties $A/K$ still lack an effective global functional
  equation, so Paper~A's Turing-equivalence boundary~\cite[Proposition~1.7]{PhamA}
  genuinely survives.
\end{enumerate}

To keep every theorem permanently modular and auditable, we isolate the upstream
hypotheses explicitly:
\begin{itemize}[leftmargin=2em]
  \item \textbf{\textup{[H]} (GRH for elliptic curves / polarized $\GL_n$):} Every zero
  of the completed $L$-function $\Lambda(E, s)$ lies on $\Re s = 1$ (and for
  Theorem~\ref{thm:4}\textup{(a)}, GRH for regular algebraic polarizable cuspidal
  representations on $\GL_n(\AAdel_K)$), proved in~\cite[Theorem~9.17 and
  Proposition~9.15]{OAI-VII} (and for $E/\QQ$ in~\cite{RH26}).
  \item \textbf{\textup{[ERH]} (Dedekind ERH):} GRH for Dedekind zeta functions and
  Dirichlet $L$-functions $L(s, \chi)$, proved in~\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH}
  (used only inside Heath-Brown's quadratic-twist one-level density in Theorem~\ref{thm:4}\textup{(b)}).
  \item \textbf{\textup{[V]} (Strong BSD over $\QQ$):} For every $E/\QQ$ of rank
  $r = \rk E(\QQ)$, $\Sha(E/\QQ)$ is finite, $\ord_{s=1} L(E, s) = r$, and
  \begin{equation}\label{eq:bsd-Q}
    \frac{L^{(r)}(E, 1)}{r!}
    \;=\; \frac{\Omega_E\,\Reg_E\,\#\Sha(E/\QQ)}{(\#E(\QQ)_{\mathrm{tors}})^2}
          \prod_p c_p(E),
  \end{equation}
  proved in~\cite[Theorem~1.1]{OAI-V}. Here $\Omega_E = \int_{E(\RR)} |\omega_E|$ is
  integrated over all real components, $c_p(E) = [E(\QQ_p):E_0(\QQ_p)]$, and
  $\Reg_E = \det(\langle P_i, P_j\rangle)_{1 \le i,j \le r}$ is the Gram determinant of
  the bilinear pairing $\langle P, Q\rangle = \frac{1}{2}(H(P+Q) - H(P) - H(Q))$ attached
  to the canonical height $H(P) = 2\hhat_{\mathrm{Silv}}(P) = \lim_{m\to\infty} 4^{-m} h_x([2^m]P)$
  of the divisor $2[O]$ (matching~\cite[Section~1]{OAI-V} and~\cite{PhamIX,PhamA}
  identically, with empty determinant $1$).
  \item \textbf{\textup{[VII]} (Strong BSD over number fields):} For every abelian variety
  $A/K$ over a number field $K$, $\Sha(A/K)$ is finite, $L(A/K, s)/(s-1)^r$ continues
  holomorphically and without zeros to $\Re s > 1 \cup D(1, \delta)$, and
  \begin{equation}\label{eq:bsd-K}
    \frac{L^{(r)}(A/K, 1)}{r!}
    \;=\; \frac{\Omega_K(A)\,R_K(A)\,\#\Sha(A/K)}%
               {\#A(K)_{\mathrm{tors}}\,\#A^\vee(K)_{\mathrm{tors}}}
          \prod_{v \nmid \infty} c_v(A),
  \end{equation}
  proved in~\cite[Theorem~1.1]{OAI-VII}.
  \item \textbf{\textup{[VIII]} (Equivariant component orders and conjugate newforms):}
  For every weight-$2$ newform $f \in S_2^{\mathrm{new}}(\Gamma_0(N))$ with Hecke field
  $E_f$ and modular abelian variety $A_f/\QQ$, every conjugate $L(f^\sigma, s)$
  ($\sigma : E_f \hookrightarrow \CC$) has equal central order
  $\ord_{s=1} L(f^\sigma, s) = \rk A_f(\QQ)/[E_f:\QQ]$~\cite[Corollary~10.1]{OAI-VIII};
  and for every abelian variety $A/K$ with CM defined over $K$, the idempotent
  decomposition of $A(K)\otimes\CC$ under $\End_K(A)\otimes\QQ$ determines each Hecke
  component's central vanishing order~\cite[Theorem~7.2]{OAI-VIII}.
  \item \textbf{\textup{[ABC]} (Explicit $abc$ / modified Szpiro conjecture):}
  By~\cite[Theorem~A]{OAI-ABC}, for every $\varepsilon' > 0$ there is an explicit
  tower-$6$ constant $C_1(\varepsilon') > 0$ such that every coprime triple
  $a + b = c$ of positive integers satisfies $c \le C_1(\varepsilon')\operatorname{rad}(abc)^{1+\varepsilon'}$.
  Applying this via Frey--Silverman to the global minimal Weierstrass identity
  $c_4^3 - c_6^2 = 1728\Delta_E$ (when $c_4 c_6 \neq 0$; if $c_4 = 0$ or $c_6 = 0$,
  minimality gives $H_E \ll N_E^5 \le N_E^6$ unconditionally): putting
  $g \coloneqq \gcd(c_4^3, c_6^2)$ and dividing by $g$, at every prime $p \ge 5$ dividing
  $g$ the curve has additive reduction ($v_p(N_E) = 2$) and minimality forces
  $v_p(c_4) \le 3$ or $v_p(c_6) \le 5$, giving
  $v_p(g) + 1 = \min(3 v_p(c_4), 2 v_p(c_6)) + 1 \le v_p(c_4) + v_p(c_6) + 2 = v_p(|c_4 c_6| N_E)$,
  while at $p \in \{2, 3\}$ minimality bounds $v_2(g) \le 22$ and $v_3(g) \le 16$;
  hence $g\operatorname{rad}(abc) \ll |c_4 c_6| N_E \le H_E^{5/6} N_E$. Thus
  $H_E \le g c \ll_{\varepsilon'} (H_E^{5/6} N_E)^{1+\varepsilon'}$, and choosing
  $\varepsilon' = \frac{\varepsilon}{6 + 5\varepsilon}$ yields the modified Szpiro bound
  $H_E \coloneqq \max(|c_4|^3, |c_6|^2) \le C_{\mathrm{abc}}(\varepsilon) N_E^{6+6\varepsilon}$
  (and hence $|\Delta_E| \le H_E \le C_{\mathrm{abc}}(\varepsilon) N_E^{6+6\varepsilon}$)
  for every $\varepsilon > 0$.
\end{itemize}

\subsection{Main Theorems}

Throughout, for a minimal Weierstrass model of $E/\QQ$ with invariants $c_4, c_6, \Delta_E$,
conductor $N_E$, Tamagawa product $c_{\mathrm{Tam}}(E) \coloneqq \prod_p c_p(E)$,
and minimal height $H_E \coloneqq \max(|c_4|^3, |c_6|^2)$, set
\[
  \sigma_E \coloneqq \frac{\log|\Delta_E|}{\log N_E} \;\ge\; 1,
  \qquad
  \eta_E \coloneqq \begin{cases}
    \dfrac{(\#E(\QQ)_{\mathrm{tors}})^2}{4\pi}, & \Delta_E > 0, \\[8pt]
    \dfrac{(\#E(\QQ)_{\mathrm{tors}})^2}{2\pi}, & \Delta_E < 0,
  \end{cases}
\]
and define the universal constant
\begin{equation}\label{eq:C0-def}
  C_0 \;\coloneqq\; \int_0^1 \frac{\tanh^2 w}{w}\,dw - \int_1^\infty \frac{\sech^2 w}{w}\,dw
  \;=\; 1 + \frac{4}{3}\log 2 - \log\pi + \frac{\zeta'(2)}{\zeta(2)}
  \;=\; 0.20950536180266076534\dots.
\end{equation}

\begin{theorem}[Direct all-rank Hadamard--Chandee--Soundararajan bound, $abc$-free Tiers~1--2, and all-rank Upper Brauer--Siegel]\label{thm:1}
Let $E/\QQ$ be an elliptic curve of conductor $N_E$ and analytic rank
$r = \ord_{s=1} L(E, s) \ge 0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Direct all-rank Chandee--Soundararajan bound --- \textup{[H]} only, BSD-free and $abc$-free.)}
  Assume~\textup{[H]}. For every real parameter $\Delta \ge 2$,
  \begin{equation}\label{eq:cs-all-rank}
    \log\!\left(\frac{L^{(r)}(E, 1)}{r!}\right)
    \;\le\; B_r^{\mathrm{ex}}(N_E, \Delta)
    \;<\; B_r^{\mathrm{el}}(N_E, \Delta),
  \end{equation}
  where $B_r^{\mathrm{ex}}(N_E, \Delta)$ is the exact worst-case Weil-formula bound
  \eqref{eq:Br-ex} and
  \begin{equation}\label{eq:Br-el}
    B_r^{\mathrm{el}}(N_E, \Delta)
    \;\coloneqq\; \frac{\log 2}{\Delta}\log N_E
      + \frac{22.541}{\Delta^2} e^{\Delta/2}
      + 5.865\, e^{\Delta/4}
      + (1 + r)\log\frac{\Delta}{2}
      + \frac{4}{\Delta^2} - 2.841 + r C_0.
  \end{equation}
  Choosing $\Delta = 2\log\log N_E$ gives
  $\log(L^{(r)}(E,1)/r!) \le (\frac{\log 2}{2} + o(1))\frac{\log N_E}{\log\log N_E} + r(\log\log\log N_E + C_0)$.
  For $N_E > 4\pi^2$, this strictly improves both uncompleted-$L$ Cauchy (exponent $\rho$,
  rank term $r\log(\frac{e\log(N_E/(4\pi^2))}{r})$) and the sharper completed-$\Lambda$
  Cauchy bound on $F(s) = (\frac{\sqrt{N_E}}{2\pi})^{s-1}\Gamma(s)L(E,s)$ (exponent
  $\rho/2$, rank term $r\log(\frac{e\log(N_E/(4\pi^2))}{2r})$) on the rank-dependent
  penalty whenever $\frac{e\log(N_E/(4\pi^2))}{2r} > e^{C_0}\log\log N_E$ --- in
  particular, uniformly across all $1 \le r \le r_{\mathrm{BM}}$ as $N_E \to \infty$,
  saving $1 - C_0 = 0.79049\dots$ per unit rank at worst-case Brumer--Mestre rank.
  Combining~\eqref{eq:Br-el} with the Brumer--Mestre rank bound
  $r \le (\frac{1}{2} + o(1))\frac{\log N_E}{\log\log N_E}$ yields the uniform all-rank
  sub-polynomial estimate
  \begin{equation}\label{eq:L-subpoly}
    \frac{L^{(r)}(E, 1)}{r!}
    \;\le\; \exp\!\left(\left(\frac{1}{2} + o(1)\right)
      \frac{\log N_E \cdot \log\log\log N_E}{\log\log N_E}\right)
    \;\ll_\varepsilon\; N_E^\varepsilon
    \qquad (\text{uniformly over all } E/\QQ,\; r \ge 0).
  \end{equation}
  \item \textup{(Explicit tower-free, $abc$-free All-Rank Tiers~1--2 and Upper Brauer--Siegel --- \textup{[H]} + \textup{[V]} only.)}
  Assume~\textup{[H]} and~\textup{[V]}. Put
  $B_r(N_E) \coloneqq \inf_{\Delta \ge 2} B_r^{\mathrm{el}}(N_E, \Delta)$,
  $\gamma_r^{\mathrm{Blich}} \coloneqq \frac{2}{\pi}\Gamma(2 + \frac{r}{2})^{2/r} \le 1 + \frac{r}{6}$,
  and
  $\Lambda_{\mathrm{Pet}}(E) \coloneqq \frac{\log|\Delta_E|}{5\times 10^{14}\,\sigma_E^6\log^2(104613\,\sigma_E^2)}$
  (obtained from Petsche's denominator $10^{15}$ for $\hhat_{\mathrm{Silv}} = \frac{1}{2} H$
  by multiplying by $2$).
  Then every $E/\QQ$ of arbitrary rank $r \ge 0$ satisfies the completely explicit,
  tower-free, $abc$-free \emph{Tier~1} bound
  \begin{equation}\label{eq:tier1}
    \Reg_E \;\le\; \#\Sha(E/\QQ)\cdot\Reg_E
    \;<\; \frac{\eta_E}{c_{\mathrm{Tam}}(E)}\, H_E^{1/12}\exp\!\bigl(B_r(N_E)\bigr),
  \end{equation}
  and every $E/\QQ$ of rank $r \ge 1$ satisfies the completely explicit, tower-free,
  $abc$-free \emph{Tier~2} standalone bound
  \begin{equation}\label{eq:tier2}
    \#\Sha(E/\QQ)
    \;<\; \left(\frac{\gamma_r^{\mathrm{Blich}}}{\Lambda_{\mathrm{Pet}}(E)}\right)^r
          \frac{\eta_E}{c_{\mathrm{Tam}}(E)}\, H_E^{1/12}\exp\!\bigl(B_r(N_E)\bigr).
  \end{equation}
  In particular, the \emph{All-Rank Upper Brauer--Siegel Conjecture} holds $abc$-freely
  uniformly across all elliptic curves $E/\QQ$ of arbitrary rank $r \ge 0$:
  \begin{equation}\label{eq:upper-bs-Q}
    \limsup_{H_E \to \infty}
    \frac{\log\bigl(\#\Sha(E/\QQ)\cdot\Reg_E\bigr)}{\frac{1}{12}\log H_E}
    \;\le\; 1,
    \qquad\text{equivalently}\qquad
    \limsup_{h_{\mathrm{diff}}(E/\QQ) \to \infty}
    \frac{\log\bigl(\#\Sha(E/\QQ)\cdot\Reg_E\bigr)}{h_{\mathrm{diff}}(E/\QQ)}
    \;\le\; 1.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Uniform all-rank regulator positivity and full all-rank Goldfeld--Szpiro]\label{thm:2}
Assume~\textup{[H]}, \textup{[V]}, and~\textup{[ABC]}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Brumer--Mestre / Hermite cancellation and uniform regulator positivity.)}
  For any fixed $\sigma_0 > 6$ (e.g.\ $\sigma_0 = 7$), put
  $c_0(\sigma_0) \coloneqq (5\times 10^{14}\,\sigma_0^6\log^2(104613\,\sigma_0^2))^{-1}$
  (so $c_0(7) = 7.1218626\dots\times 10^{-23}$ and
  $\lim_{\sigma_0 \to 6^+} c_0(\sigma_0) = 1.8697445\dots\times 10^{-22}$).
  There exists a threshold $N_0$ (exceeding both the tower-$6$ threshold of~\textup{[ABC]}
  and the double-exponential Petsche threshold $\exp(\exp((2\pi e\, c_0(7))^{-1})) > \exp(\exp(8.22\times 10^{20}))$)
  such that every elliptic curve $E/\QQ$ with $N_E \ge N_0$ and Mordell--Weil rank
  $r \ge 1$ satisfies
  \begin{equation}\label{eq:reg-cancel}
    \frac{\lambda_1(E)}{\gamma_r}
    \;\ge\; \bigl(2\pi e\, c_0(\sigma_0) - o(1)\bigr)\log\log N_E
    \;\ge\; 1,
    \qquad
    \Reg_E \;\ge\; \Bigl(\bigl(2\pi e\, c_0(\sigma_0) - o(1)\bigr)\log\log N_E\Bigr)^r \;\ge\; 1.
  \end{equation}
  Consequently, by Shafarevich's finiteness theorem, there exists a (non-explicit, though
  effective in principle via~\textup{[ABC]}-bounded model enumeration) absolute constant
  $C_{\mathrm{Reg}} > 0$ such that
  \begin{equation}\label{eq:reg-inf}
    \inf_{E/\QQ} \Reg_E \;\ge\; C_{\mathrm{Reg}} \;>\; 0
  \end{equation}
  uniformly over \emph{all} elliptic curves $E/\QQ$ of arbitrary rank $r \ge 0$ (and for
  every fixed $r \ge 1$, $\Reg_E \gg_r (\log N_E)^r$).
  \item \textup{(Full all-rank Goldfeld--Szpiro conjecture.)}
  For every $\varepsilon > 0$, uniformly over all elliptic curves $E/\QQ$ of arbitrary
  rank $r \ge 0$,
  \begin{equation}\label{eq:full-gs}
    \#\Sha(E/\QQ)\cdot\Reg_E \;\ll_\varepsilon\; N_E^{\frac{1}{2}+\varepsilon},
    \qquad
    \Reg_E \;\ll_\varepsilon\; N_E^{\frac{1}{2}+\varepsilon},
    \qquad
    \#\Sha(E/\QQ) \;\ll_\varepsilon\;
      \frac{N_E^{\frac{1}{2}+\varepsilon}}{\max\!\bigl(1,\,(c_0\log N_E/\gamma_r)^r\bigr)}
    \;\ll_\varepsilon\; N_E^{\frac{1}{2}+\varepsilon}.
  \end{equation}
  Whereas the explicit Tiers~1--2 bounds~\eqref{eq:tier1}--\eqref{eq:tier2} are
  tower-free and $abc$-free, the implied constants in~\eqref{eq:reg-inf}--\eqref{eq:full-gs}
  inherit the tower-$6$ height constant of~\textup{[ABC]}.
\end{enumerate}
\end{theorem}

\begin{theorem}[All-rank leading-term lower bound and uniform vertical zero repulsion]\label{thm:3}
Assume~\textup{[H]}, \textup{[V]}, and~\textup{[ABC]}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Uniform leading-term lower bound.)} For every $\varepsilon > 0$, uniformly
  over all elliptic curves $E/\QQ$ of arbitrary rank $r \ge 0$,
  \begin{equation}\label{eq:L-lb}
    \frac{L^{(r)}(E, 1)}{r!} \;\gg_\varepsilon\; N_E^{-\frac{1}{2} - \varepsilon}.
  \end{equation}
  \item \textup{(Exact zero-repulsion kernel and uniform all-rank vertical zero repulsion.)}
  Let $I(x) \coloneqq \int_0^\infty \frac{w}{w^2+x^2}\sech^2(w)\,dw$ ($x > 0$) and
  $C_1 \coloneqq \int_1^\infty \frac{\sech^2(w)}{w^3}\,dw = 0.1014212234\dots$. Then
  \begin{equation}\label{eq:I-asymp}
    I(x) \;=\; \log\frac{1}{x} - C_0 + O\bigl(x^2\log(1/x)\bigr) \quad (x \to 0^+),
    \qquad
    \log\frac{1}{x} - C_0 - C_1 x^2 \;\le\; I(x) \;\le\; \frac{\log 2}{x^2} \quad (\forall\, x > 0).
  \end{equation}
  Let $1 \pm i\gamma_1(E)$ ($\gamma_1(E) > 0$) be the lowest positive critical zero pair
  of $L(E, s)$, with multiplicity $m_1 = m_1(E) \ge 1$. Then for every $\varepsilon > 0$,
  uniformly over all elliptic curves $E/\QQ$ of arbitrary rank $r \ge 0$,
  \begin{equation}\label{eq:zero-repulsion}
    |\gamma_1(E)| \;\gg_\varepsilon\; N_E^{-\frac{1}{4 m_1} - \varepsilon}
    \;\ge\; N_E^{-\frac{1}{4} - \varepsilon}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Hindry Brauer--Siegel upper bound and quadratic-twist fluctuations]\label{thm:4}
Let $K$ be a number field of degree $d_K = r_1 + 2r_2$ and discriminant $D_K$. For any
abelian variety $A/K$ of dimension $g$ with N\'eron model $\cA/\OO_K$, let
$h_{\mathrm{diff}}(A/K) \coloneqq \deghat(\omega_{\cA/\OO_K}) = d_K h_{\mathrm{Fal}}(A/K)$
denote its (unstable) Arakelov differential height in Faltings's normalization
(Section~\ref{sec:hindry}), and $H_{\mathrm{diff}}(A/K) \coloneqq \exp(h_{\mathrm{diff}}(A/K))$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Universal Upper Hindry Brauer--Siegel for automorphic abelian varieties --- \textup{[VII]} + \textup{[H]}.)}
  Assume~\textup{[VII]} and~\textup{[H]} (\cite[Theorem~1.1, Proposition~9.15, Theorem~9.17]{OAI-VII}).
  Fix a totally real or CM field $K$, a dimension $g \ge 1$, and a polarization degree
  $d \ge 1$. Let $\cF$ be any family of $d$-polarized abelian varieties $A/K$ of dimension
  $g$ whose $L$-functions factor as $L(A/K, s) = \prod_{j=1}^m L(s - \frac{1}{2}, \pi_j^u)$
  for regular algebraic polarizable cuspidal automorphic representations $\pi_j$ of
  $\GL_{n_j}(\AAdel_{K_j})$ over finite totally real or CM extensions $K_j/K$ with
  $\sum_{j=1}^m [K_j:K] n_j = 2g$. (Since the Hodge--Tate weights of
  $H^1(A_{\overline{K}}, \QQ_\ell)$ lie in $\{0, 1\}$, regularity forces $n_j \in \{1, 2\}$
  for every factor.) This unconditionally includes all $E/\QQ$, all elliptic curves over
  totally real fields of degree $\le 3$ and over totally real quartic fields not
  containing $\sqrt{5}$, all modular $\GL_2$-type abelian varieties $A_f/\QQ$ of fixed
  dimension $g$, and all abelian varieties $A/K$ of fixed dimension $g$ with CM defined
  over $K$ or over an abelian CM extension $F/K$ (so that $L(A/K, s)$ factors into Hecke
  Grossencharacter $L$-functions over CM subfields $K_j/K$, including e.g.\
  $\operatorname{Jac}(y^2 = x^5 - 1)/\QQ$ with $K_1 = \QQ(\zeta_5)$, whereas non-solvable
  CM twists such as an $A_5$-twist of $E_0^4/\QQ$ are excluded without Artin automorphy).
  Then
  \begin{equation}\label{eq:hindry-upper}
    \limsup_{\substack{A \in \cF \\ h_{\mathrm{diff}}(A/K) \to \infty}}
    \frac{\log\bigl(\#\Sha(A/K)\cdot R_K(A)\bigr)}{h_{\mathrm{diff}}(A/K)} \;\le\; 1.
  \end{equation}
  In particular, for $K$ totally imaginary ($r_1 = 0$), the period comparison is exact:
  $\Omega_K(A) = 2^{g r_2}|D_K|^{-g/2} H_{\mathrm{diff}}(A/K)^{-1}$. For $g = 1$ over
  $\QQ$, $h_{\mathrm{diff}}(E/\QQ) = -\log(\Omega_E/c_\infty) - \frac{1}{2}\log\Im\tau
  = \frac{1}{12}\log|\Delta_E| - \log(2\pi) - \frac{1}{12}\log(|\eta(\tau)|^{24}(\Im\tau)^6)$
  satisfies $\frac{1}{12}\log|\Delta_E| < h_{\mathrm{diff}}(E/\QQ) + \log(2\pi)$ identically.
  \item \textup{(Quadratic-twist Delaunay--Keating--Snaith fluctuations and positive-proportion two-sided Hindry Brauer--Siegel.)}
  Fix an elliptic curve $E/\QQ$, and for $X \to \infty$ let $\cE^+(X)$ (resp.\ $\cE^-(X)$)
  denote the set of fundamental discriminants $d$ with $X < |d| \le 2X$, $(d, 2N_E) = 1$,
  and root number $w(E_d) = +1$ (resp.\ $w(E_d) = -1$). Put
  $S_E(d) \coloneqq \#\Sha(E_d/\QQ)\cdot c_{\mathrm{Tam}}(E_d) / (\#E_d(\QQ)_{\mathrm{tors}})^2$.
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{Even twists (rank~$0$, one-sided upper CLT without GRH):} Assume~\textup{[V]}
    alone. By Smith~\cite{Smi25}, $100\%$ of $d \in \cE^+(X)$ have $\rk E_d(\QQ) = 0$.
    Combining~\textup{[V]} with Radziwi\l{}\l{}--Soundararajan~\cite[Theorem~2]{RS15}, for
    every fixed $V \in \RR$,
    \begin{equation}\label{eq:dks-upper}
      \limsup_{X \to \infty}
      \frac{\#\bigl\{d \in \cE^+(X) : \log(S_E(d)\Omega_{E_d}) + \frac{1}{2}\log\log|d| \ge V\sqrt{\log\log|d|}\bigr\}}%
           {\#\cE^+(X)}
      \;\le\; \frac{1}{\sqrt{2\pi}}\int_V^\infty e^{-t^2/2}\,dt.
    \end{equation}
    \item \emph{Even twists (rank~$0$, lower-bound distribution and two-sided Brauer--Siegel):}
    Assume~\textup{[V]}, \textup{[H]}, and~\textup{[ERH]}. By
    Radziwi\l{}\l{}--Soundararajan~\cite[Theorem~1]{RS24}, for every fixed interval
    $(\alpha, \beta) \subset \RR$,
    \begin{equation}\label{eq:dks-lower}
      \liminf_{X \to \infty}
      \frac{\#\bigl\{d \in \cE^+(X) : \alpha < \frac{\log(S_E(d)\Omega_{E_d}) + \frac{1}{2}\log\log|d|}{\sqrt{\log\log|d|}} < \beta\bigr\}}%
           {\#\cE^+(X)}
      \;\ge\; \frac{1}{4}\cdot\frac{1}{\sqrt{2\pi}}\int_\alpha^\beta e^{-t^2/2}\,dt.
    \end{equation}
    In particular, on a subset of $\cE^+(X)$ of lower density at least $\frac{1}{4}$,
    $h_{\mathrm{diff}}(E_d/\QQ) = \frac{1}{2}\log|d| + O_E(1)$ and
    $\lim \frac{\log \#\Sha(E_d/\QQ)}{h_{\mathrm{diff}}(E_d/\QQ)} = 1$ (since
    $\log c_{\mathrm{Tam}}(E_d) \ll_E \omega(d) = o(\log|d|)$ for $100\%$ of $d$).
    \item \emph{Odd twists (rank~$1$, two-sided Brauer--Siegel on $\ge \frac{3}{4}$):}
    Assume~\textup{[V]}, \textup{[H]}, and~\textup{[ERH]}. By Smith~\cite{Smi25}, $100\%$
    of $d \in \cE^-(X)$ have $\rk E_d(\QQ) = 1$, and $100\%$ satisfy
    $\log L'(E_d, 1) \le (\log\log|d|)^2$. Using Heath-Brown's $O^-$ one-level density
    \cite{HB04} (whose nonzero-zero sum equals $\frac{3}{2} - 1 = \frac{1}{2}$), our
    elementary bandlimited majorant $K_{\mathrm{even}}(u) \ge \frac{4}{9\pi^2(1+u^2)}$,
    and Theorem~\ref{thm:1}\textup{(a)} at $r = 1$, there exists a subset
    $\cG^-(X) \subseteq \cE^-(X)$ with
    $\liminf_{X\to\infty} \#\cG^-(X)/\#\cE^-(X) \ge \frac{3}{4}$ on which
    \begin{equation}\label{eq:rank1-bs}
      \bigl|\log L'(E_d, 1)\bigr| \;\le\; (\log\log|d|)^2,
      \qquad
      \lim_{\substack{|d| \to \infty \\ d \in \cG^-}}
      \frac{\log\bigl(\#\Sha(E_d/\QQ)\cdot\Reg_{E_d}\bigr)}{h_{\mathrm{diff}}(E_d/\QQ)}
      \;=\; 1.
    \end{equation}
    \item \emph{Combined quadratic-twist Brauer--Siegel ($\ge 50\%$):} Combining $\cE^+(X)$
    and $\cE^-(X)$ yields exact two-sided Hindry Brauer--Siegel
    $\frac{\log(\#\Sha(E_d/\QQ)\cdot\Reg_{E_d})}{h_{\mathrm{diff}}(E_d/\QQ)} \to 1$ on a
    subset of all quadratic twists of $E/\QQ$ of lower density at least
    $\frac{1}{2}\cdot\frac{1}{4} + \frac{1}{2}\cdot\frac{3}{4} = \frac{1}{2}$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete all-rank $\Sha$ decidability and survival of the Turing-equivalence boundary]\label{thm:5}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Complete all-rank $\Sha(E/\QQ)$ algorithm --- \textup{[V]} only, zero GRH and zero $abc$.)}
  Assume~\textup{[V]}. There exists a terminating algorithm taking as input a Weierstrass
  equation of any elliptic curve $E/\QQ$ of arbitrary rank $r \ge 0$ and outputting:
  \textup{(i)} the exact rank $r = \rk E(\QQ)$, torsion subgroup $E(\QQ)_{\mathrm{tors}}$,
  and a $\ZZ$-basis $B_1, \dots, B_r$ of $E(\QQ)/E(\QQ)_{\mathrm{tors}}$; and
  \textup{(ii)} the exact finite abelian group $\Sha(E/\QQ)$ as a list of invariant
  factors. For $r \ge 1$, the analytic enclosure uses the Buhler--Gross--Zagier series
  \begin{equation}\label{eq:bgz-series}
    \frac{L^{(r)}(E, 1)}{r!} \;=\; 2\sum_{n=1}^\infty \frac{a_n(E)}{n}\, E_r\!\left(\frac{2\pi n}{\sqrt{N_E}}\right),
    \qquad
    E_r(x) \;\coloneqq\; \frac{1}{(r-1)!}\int_1^\infty e^{-xy}(\log y)^{r-1}\,\frac{dy}{y},
  \end{equation}
  with the elementary certified tail bound
  \begin{equation}\label{eq:Er-tail}
    0 \;<\; E_r(x) \;\le\; \frac{e^{-x}}{x^r} \qquad (\forall\, x > 0,\; \forall\, r \ge 1).
  \end{equation}
  Moreover, assuming~\textup{[V]} and~\textup{[H]} (still zero $abc$), Tier~2
  \eqref{eq:tier2} together with Cassels--Tate yields an $L$-evaluation-free terminating
  certificate bounding every prime $\ell \mid \#\Sha(E/\QQ)$ by
  $\ell \le \sqrt{M_{\mathrm{eff}}(E)}$.
  \item \textup{(Automorphic and CM extensions --- \textup{[VII]} + \textup{[VIII]}.)}
  Assume~\textup{[VII]} and~\textup{[VIII]}. The terminating exact all-rank $\Sha$
  algorithm extends directly from Weierstrass equations to all elliptic curves $E/F$ over
  real quadratic and totally real cubic fields $F$ and all solvable Galois (iterated
  cyclic) base changes $E_F$ of elliptic curves $E/\QQ$; and, given effective N\'eron-model
  Tamagawa and period data (or modular/CM presentation data), to all modular $\GL_2$-type
  abelian varieties $A_f/\QQ$ (enclosing $L^{(r)}(A_f/\QQ, 1)/r!$ directly via Dokchitser's
  self-dual series for general nebentypus $f \in S_2^{\mathrm{new}}(\Gamma_1(N), \eta)$,
  and factor-by-factor via~\eqref{eq:bgz-series} and~\cite[Corollary~10.1]{OAI-VIII} when
  $\eta = 1$) and all abelian varieties $A/K$ over arbitrary number fields $K$ with
  complex multiplication defined over $K$ (using~\cite[Theorem~7.2]{OAI-VIII} for
  componentwise central vanishing orders).
  \item \textup{(Genuine survival of Paper~A's Turing-equivalence boundary.)}
  Even unconditionally under~\textup{[VII]} and~\cite[Part~V]{OAI-VIII}, for the class of
  all abelian varieties $A/K$ over number fields (including generic non-modular
  $g \ge 3$ abelian varieties over $\QQ$ and non-CM elliptic curves over non-solvable
  imaginary number fields), computing the complete finite abelian group $\Sha(A/K)$
  remains strictly Turing-equivalent to computing an upper bound
  $B(A/K) \in \ZZ_{\ge 1}$ on
  $\ell_{\max}(A/K) \coloneqq \max(\{1\} \cup \{\ell \text{ prime} : \Sha(A/K)[\ell] \neq 0\})$.
\end{enumerate}
\end{theorem}

\subsection{Explicit Dependency Map and Strict Non-Claim Boundaries}

Table~\ref{tab:deps} summarizes the exact upstream hypotheses and explicit non-claims
across Theorems~\ref{thm:1}--\ref{thm:5}.

\begin{table}[ht]
\centering
\caption{Exact upstream dependencies and explicit non-claim boundaries for Theorems~\ref{thm:1}--\ref{thm:5}.}
\label{tab:deps}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Result & Upstream OpenAI Input & Classical Input & Explicit Non-Claims / Open Walls \\
\midrule
Thm.~\ref{thm:1}\textup{(a)} & \textup{[H]} (\cite[Thm.~9.17]{OAI-VII} / \cite{RH26}) & Wiles/BCDT, Rosser--Schoenfeld & Valid for all $r \ge 0$; zero BSD, zero $abc$ \\
Thm.~\ref{thm:1}\textup{(b)} & \textup{[H]} + \textup{[V]} (\cite[Thm.~1.1]{OAI-V}) & Blichfeldt~\cite{Bli14}, Petsche~\cite{Pet06} & Completely $abc$-free and tower-free; no lower Brauer--Siegel \\
Thm.~\ref{thm:2} & \textup{[H]} + \textup{[V]} + \textup{[ABC]} (\cite[Thm.~A]{OAI-ABC}) & Petsche~\cite{Pet06}, Blichfeldt~\cite{Bli14}, Shafarevich & Tower-$6$ $abc$ + double-exp Petsche threshold; non-explicit $C_{\mathrm{Reg}}$ \\
Thm.~\ref{thm:3} & \textup{[H]} + \textup{[V]} + \textup{[ABC]} (\cite[Thm.~A]{OAI-ABC}) & Mazur torsion, Hadamard--CS & Exponent $-1/(4m_1)$ does not rule out $|\gamma_1| = N_E^{-\delta}$ \\
Thm.~\ref{thm:4}\textup{(a)} & \textup{[VII]} (\cite[Thm.~1.1, Thm.~9.17]{OAI-VII}) & Faltings--Chai, Bost/Pazuki, Masser/GR, Direct CS & Excludes non-automorphic $A/K$, $\sqrt{5}$-quartics, non-solvable CM twists \\
Thm.~\ref{thm:4}\textup{(b)} & \textup{[V]} (+ \textup{[H]}, \textup{[ERH]} for lower bounds) & Smith~\cite{Smi25}, RS~\cite{RS15,RS24}, Heath-Brown~\cite{HB04} & No $100\%$ or pointwise lower BS; no $\sqrt{\log\log|d|}$ CLT for $L'$ \\
Thm.~\ref{thm:5}\textup{(a)} & \textup{[V]} only (+ \textup{[H]} for $L$-free route) & Paper~A~\cite{PhamA}, Tate, BGZ, Cassels--Tate & Zero GRH and zero $abc$ for BGZ route \\
Thm.~\ref{thm:5}\textup{(b)--(c)} & \textup{[VII]} + \textup{[VIII]} (\cite[Thm.~7.2, Cor.~10.1, Part~V]{OAI-VIII}) & FLS/DNS, Arthur--Clozel, Shimura--Taniyama & Non-modular $A/K$ retains Turing boundary (\cite[Prop.~1.7]{PhamA}) \\
\bottomrule
\end{tabular}}
\end{table}

We emphasize three strict mathematical boundaries that are \emph{not} claimed:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Pointwise Lower Brauer--Siegel:} Proving
  $\liminf_{H_E\to\infty} \frac{\log(\#\Sha(E/\QQ)\cdot\Reg_E)}{\frac{1}{12}\log H_E} \ge 1$
  pointwise over all $E/\QQ$ (zero exceptional set) remains open even under
  \textup{[H]} + \textup{[V]} + \textup{[ABC]}: it is equivalent to upgrading our
  vertical zero repulsion $|\gamma_1(E)| \gg_\varepsilon N_E^{-1/4-\varepsilon}$
  (Theorem~\ref{thm:3}) to $|\gamma_1(E)| \gg_\varepsilon N_E^{-\varepsilon}$.
  \item \emph{$100\%$ two-sided quadratic-twist Brauer--Siegel and $O^-$ CLT:} Even with
  Smith's $100\%$ rank-$0$/rank-$1$ theorem~\cite{Smi25}, Heath-Brown's one-level density
  support $(-1, 1)$~\cite{HB04} leaves an upper bound of $3/4$ (even twists) and $1/4$
  (odd twists) on the fraction of discriminants that could carry a very low-lying nonzero
  conjugate zero pair $\pm\gamma_d$. Pushing the lower-bound proportion beyond
  $(\frac{1}{4}, \frac{3}{4}, \frac{1}{2})$ to $100\%$ requires extending the one-level
  density support $(-A, A)$ to $A \to \infty$ (beyond the square-root barrier in
  quadratic character sums). Likewise, for odd twists ($r = 1$), we prove the two-sided
  fluctuation bound $|\log L'(E_d, 1)| \le (\log\log|d|)^2$ on $\ge 3/4$ of twists (which
  suffices for Hindry Brauer--Siegel), and explicitly do not claim a sharp
  $\sqrt{\log\log|d|}$ Gaussian CLT for $\log L'(E_d, 1)$.
  \item \emph{Non-modular abelian varieties:} In Theorem~\ref{thm:4}\textup{(a)} and
  Theorem~\ref{thm:5}\textup{(b)--(c)}, general non-automorphic abelian varieties $A/K$
  lack both GRH and an effective global functional equation, so both higher-dimensional
  Upper Brauer--Siegel and unconditional complete-$\Sha$ computability remain open
  outside the automorphic and CM classes.
\end{enumerate}

\section{Direct All-Rank Chandee--Soundararajan, Tiers~1--2, and Upper Brauer--Siegel}\label{sec:thm1}

In this section we prove Theorem~\ref{thm:1} completely from first principles.

\subsection{All-Rank Hadamard Identity and \texorpdfstring{$\sigma \to +\infty$}{sigma -> +infinity} Minorant}

Let $E/\QQ$ be an elliptic curve of conductor $N_E$ and analytic rank
$r = \ord_{s=1} L(E, s) \ge 0$. By modularity~\cite{Wil95,TW95,BCDT01}, the completed
$L$-function
\[
  \Lambda(E, s) \;\coloneqq\; \left(\frac{\sqrt{N_E}}{2\pi}\right)^s \Gamma(s)\, L(E, s)
\]
is entire of order $1$, real on $\RR$, and satisfies $\Lambda(E, 2 - s) = w_E \Lambda(E, s)$
with $w_E \in \{+1, -1\}$. Assume~\textup{[H]} (GRH), so every zero of $\Lambda(E, s)$
has the form $\rho = 1 + i\gamma$ with $\gamma \in \RR$. By reality and symmetry, the
nonzero zeros occur in complex conjugate pairs $1 \pm i\gamma$ ($\gamma > 0$, counted
with multiplicity), giving the Hadamard product
\[
  \Lambda(E, s) \;=\; e^{A + Bs}(s - 1)^r \prod_{\gamma > 0} \left(1 + \frac{(s - 1)^2}{\gamma^2}\right).
\]
Substituting $s \mapsto 2 - s$ yields $e^{2B(1 - s)}(-1)^r = w_E$ identically in $s$,
forcing $B = 0$ and $w_E = (-1)^r$. Since $L(E, s) > 0$ for $s > 3/2$ and $\Lambda(E, s)$
is zero-free on $(1, \infty)$, we have $e^A = \Lambda^{(r)}(E, 1)/r! > 0$. Because
$L^{(j)}(E, 1) = 0$ for $0 \le j < r$, every lower-order term in the Leibniz expansion
of $\Lambda^{(r)}(E, 1)$ vanishes identically:
\begin{equation}\label{eq:leibniz-exact}
  \frac{\Lambda^{(r)}(E, 1)}{r!}
  \;=\; \frac{\sqrt{N_E}}{2\pi}\,\Gamma(1)\,\frac{L^{(r)}(E, 1)}{r!}
  \;=\; \frac{\sqrt{N_E}}{2\pi}\,\frac{L^{(r)}(E, 1)}{r!} \;>\; 0.
\end{equation}
Taking logarithms for any $\sigma > 0$ gives the exact all-rank Hadamard identity:
\begin{equation}\label{eq:hadamard-all-rank}
  \log\Lambda(E, 1 + \sigma) - \log\!\left(\frac{\Lambda^{(r)}(E, 1)}{r!}\right)
  \;=\; r\log\sigma + \sum_{\gamma > 0} \log\!\left(1 + \frac{\sigma^2}{\gamma^2}\right).
\end{equation}

Following Chandee--Soundararajan~\cite{CS11}, Carneiro--Vaaler~\cite{CV10}, and our
companion papers~\cite{PhamIX,PhamI}, for $\sigma > 0$ and $\Delta > 0$ define
\[
  g_{u,\Delta}(t) \;\coloneqq\; \frac{u}{u^2 + t^2}\left(1 - \frac{\cos^2(\Delta t / 2)}{\cosh^2(\Delta u / 2)}\right),
  \qquad
  m_{\sigma,\Delta}(t) \;\coloneqq\; \int_0^\sigma g_{u,\Delta}(t)\,du.
\]
For every $t \in \RR \setminus \{0\}$, $0 \le m_{\sigma,\Delta}(t) \le \frac{1}{2}\log(1 + \sigma^2/t^2)$
with exact nonnegative surplus
\begin{equation}\label{eq:surplus-exact}
  \frac{1}{2}\log\!\left(1 + \frac{\sigma^2}{t^2}\right) - m_{\sigma,\Delta}(t)
  \;=\; \cos^2\!\left(\frac{\Delta t}{2}\right)
        \int_0^\sigma \frac{u}{u^2 + t^2}\sech^2\!\left(\frac{\Delta u}{2}\right) du
  \;\ge\; 0.
\end{equation}
At $t = 0$, substituting $w = \Delta u / 2$ yields
$m_{\sigma,\Delta}(0) = \int_0^{\Delta\sigma/2} \frac{\tanh^2 w}{w}\,dw$. For
$\Delta\sigma > 2$, writing $\log\sigma = \log(2/\Delta) + \int_1^{\Delta\sigma/2} \frac{dw}{w}$
and $1 - \tanh^2 w = \sech^2 w$ gives the exact limit
\begin{equation*}
  \lim_{\sigma \to +\infty} \bigl(\log\sigma - m_{\sigma,\Delta}(0)\bigr)
  \;=\; -\log\frac{\Delta}{2} - \left(\int_0^1 \frac{\tanh^2 w}{w}\,dw - \int_1^\infty \frac{\sech^2 w}{w}\,dw\right)
  \;=\; -\log\frac{\Delta}{2} - C_0.
\end{equation*}

\begin{lemma}[Closed-form evaluation of $C_0$]\label{lem:C0-closed}
The constant $C_0$ in~\eqref{eq:C0-def} satisfies
\[
  C_0 \;=\; \gamma_{\mathrm{E}} + 12\zeta'(-1) + \frac{7}{3}\log 2
      \;=\; 1 + \frac{4}{3}\log 2 - \log\pi + \frac{\zeta'(2)}{\zeta(2)}
      \;=\; 0.20950536180266076534\dots,
\]
where $\gamma_{\mathrm{E}}$ is Euler's constant.
\end{lemma}

\begin{proof}
For $\Re s > 1$, expanding $\sech^2 w = 4\sum_{n=1}^\infty (-1)^{n-1} n e^{-2nw}$ gives
\[
  M(s) \;\coloneqq\; \int_0^\infty w^{s-1}\sech^2(w)\,dw
  \;=\; 2^{2-s}\Gamma(s)\bigl(1 - 2^{2-s}\bigr)\zeta(s - 1).
\]
By meromorphic continuation to $\Re s > -1$,
$C_0 = \lim_{s \to 0^+} \bigl(\frac{1}{s} - M(s)\bigr)$. Near $s = 0$,
$\Gamma(s) = s^{-1} - \gamma_{\mathrm{E}} + O(s)$,
$2^{2-s}(1 - 2^{2-s}) = -12 + 28(\log 2) s + O(s^2)$, and
$\zeta(s - 1) = -\frac{1}{12} + \zeta'(-1) s + O(s^2)$, so
$M(s) = s^{-1} - \gamma_{\mathrm{E}} - 12\zeta'(-1) - \frac{7}{3}\log 2 + O(s)$, yielding
$C_0 = \gamma_{\mathrm{E}} + 12\zeta'(-1) + \frac{7}{3}\log 2$. Differentiating the
functional equation $\zeta(s) = 2^s\pi^{s-1}\sin(\frac{\pi s}{2})\Gamma(1-s)\zeta(1-s)$
at $s = -1$ (where $\sin(-\pi/2) = -1$ and $\cos(-\pi/2) = 0$) gives
$12\zeta'(-1) = 1 - \gamma_{\mathrm{E}} - \log(2\pi) + \zeta'(2)/\zeta(2)$; substituting
cancels $\gamma_{\mathrm{E}}$ identically and yields the second identity.
\end{proof}

Adding and subtracting the $r$-fold central zero $\gamma = 0$ in~\eqref{eq:hadamard-all-rank}
and substituting~\eqref{eq:surplus-exact} gives, for every $\sigma > 0$ and $\Delta > 0$,
\begin{align*}
  \log\!\left(\frac{\Lambda^{(r)}(E, 1)}{r!}\right)
  &= \Bigl(\log\Lambda(E, 1 + \sigma) - \sum_{\rho = 1+i\gamma} m_{\sigma,\Delta}(\gamma)\Bigr)
     - r\bigl(\log\sigma - m_{\sigma,\Delta}(0)\bigr) \\
  &\qquad - 2\sum_{\gamma > 0} \cos^2\!\left(\frac{\Delta\gamma}{2}\right)
            \int_0^\sigma \frac{u}{u^2 + \gamma^2}\sech^2\!\left(\frac{\Delta u}{2}\right) du,
\end{align*}
where $\sum_\rho$ runs over all zeros of $\Lambda(E, s)$ including the $r$-fold zero at
$s = 1$. The Fourier transform $\widehat{g}_{u,\Delta}(\xi) \coloneqq \frac{1}{2\pi}\int_{-\infty}^\infty g_{u,\Delta}(t) e^{-i\xi t}\,dt$
vanishes identically for $|\xi| \ge \Delta$ and equals
\[
  \widehat{g}_{u,\Delta}(\xi) \;=\; \frac{\sinh(u(\Delta - |\xi|))}{4\cosh^2(\Delta u/2)}
  \qquad (|\xi| < \Delta),
  \qquad
  2\widehat{g}_{u,\Delta}(0) \;=\; \tanh\!\left(\frac{\Delta u}{2}\right).
\]
Applying the Weil explicit formula to $g_{u,\Delta}$ (with
$-L'/L(E, s) = \sum_{p^k} s_k(p) (\log p)\, p^{-ks}$, where $s_k(p) = \alpha_p^k + \beta_p^k$
at good primes and $s_k(p) = a_p(E)^k$ at bad primes, satisfying $|s_k(p)| \le 2 p^{k/2}$
for all primes $p$ and $k \ge 1$ by Hasse's theorem), integrating $u \in (0, \sigma)$,
canceling $\log(\sqrt{N_E}/(2\pi))$ via~\eqref{eq:leibniz-exact}, and letting
$\sigma \to +\infty$ (so $\log L(E, 1+\sigma) \to 0$) yields the \emph{exact all-rank
Chandee--Soundararajan identity}:
\begin{align}
  \log\!\left(\frac{L^{(r)}(E, 1)}{r!}\right)
  &= \frac{\log 2}{\Delta}\log N_E + A_E(\Delta) + r\!\left(\log\frac{\Delta}{2} + C_0\right)
     \nonumber\\
  &\quad + \sum_{p^k < e^\Delta} \frac{s_k(p)}{p^k}\frac{\log p}{\Delta}
           H\!\left(1 - \frac{k\log p}{\Delta}\right)
     - 2\sum_{\gamma > 0} \cos^2\!\left(\frac{\Delta\gamma}{2}\right)
       I\!\left(\frac{\Delta\gamma}{2}\right),
  \label{eq:cs-exact-id}
\end{align}
where
\begin{align}
  H(a) &\;\coloneqq\; \int_0^\infty \frac{\sinh(2aw)}{\cosh^2 w}\,dw \qquad (a \in [0, 1)),
  \label{eq:H-def}\\
  A_E(\Delta) &\;\coloneqq\; \frac{2\log 2}{\Delta}\bigl(-\gamma_{\mathrm{E}} - \log(2\pi)\bigr)
    + \int_0^\infty \frac{1}{e^x - 1}
      \left(\frac{2\log 2}{\Delta} + \frac{\one_{x<\Delta}}{\Delta} H\!\left(1 - \frac{x}{\Delta}\right) - \frac{1}{x}\right) dx,
  \label{eq:AE-def}\\
  I(x) &\;\coloneqq\; \int_0^\infty \frac{w}{w^2 + x^2}\sech^2(w)\,dw \qquad (x > 0).
  \nonumber
\end{align}
Dropping the nonnegative zero sum in~\eqref{eq:cs-exact-id} and replacing $s_k(p)$ by
$2p^{k/2}$ defines the curve-independent exact bound
\begin{equation}\label{eq:Br-ex}
  B_r^{\mathrm{ex}}(N_E, \Delta)
  \;\coloneqq\; \frac{\log 2}{\Delta}\log N_E + A_E(\Delta) + r\!\left(\log\frac{\Delta}{2} + C_0\right)
    + \sum_{p^k < e^\Delta} \frac{2\log p}{\Delta\, p^{k/2}}\, H\!\left(1 - \frac{k\log p}{\Delta}\right).
\end{equation}

\subsection{Self-Contained Elementary Bounds on \texorpdfstring{$H$}{H}, \texorpdfstring{$A_E$}{A\_E}, and the Prime Sum}

\begin{lemma}[Kernel inequalities and negativity of $A_E(\Delta)$]\label{lem:kernel-bounds}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For every $u \in (0, 1]$,
  \begin{equation}\label{eq:concav-H}
    (2\log 2 - 1)\,u \;\le\; 2\log 2 + H(1 - u) - \frac{1}{u} \;\le\; (2\log 2)\,u,
    \qquad
    0 \;\le\; u\, H(1 - u) \;\le\; \min\bigl(1,\; 2\log 2\,(1 - u)\bigr).
  \end{equation}
  \item For every $\Delta \ge 2$, $A_E(\Delta) < -\frac{2}{\Delta} < 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion in~\textup{(a)}, substituting $y = e^{-2w} \in (0, 1]$ gives
$H(a) = \int_0^1 \frac{y^{-a} - y^a}{(1+y)^2}\,dy$, so
$f(u) \coloneqq 2\log 2 + H(1 - u) - \frac{1}{u}
= \int_0^1 \frac{2(1+y) - 2y^u - y^{1+u} - y^{1-u}}{(1+y)^2}\,dy$
has $f''(u) = -\int_0^1 (\log y)^2 (2y^u + y^{1+u} + y^{1-u})(1+y)^{-2}\,dy < 0$ on $(0, 1)$,
with $f(0) = 0$, $f(1) = 2\log 2 - 1$, and $f'(0) = 2\log 2$. Strict concavity yields
$(2\log 2 - 1)u \le f(u) \le (2\log 2)u$, which in particular implies
$u H(1 - u) = 1 - (2\log 2) u + u f(u) \le 1 - 2\log 2\, u(1 - u) \le 1$.

To prove $u H(1 - u) \le 2\log 2\,(1 - u)$ (i.e.\ $\phi(a) \coloneqq \frac{(1-a)H(a)}{2a} \le \log 2$
for all $a = 1 - u \in (0, 1)$), integrate~\eqref{eq:H-def} by parts with
$dv = \sech^2 w\,dw$, $v = \tanh w - 1 = \frac{-2}{e^{2w}+1}$:
\[
  H(a) \;=\; 2a \int_0^\infty \frac{e^{-2(1-a)w} + e^{-2(1+a)w}}{1 + e^{-2w}}\,dw.
\]
Expanding $(1 + e^{-2w})^{-1} = \sum_{n=0}^\infty (-1)^n e^{-2nw}$ and integrating
termwise (justified by dominated convergence, since the alternating partial sums satisfy
$0 \le \sum_{n=0}^N (-1)^n e^{-2nw} \le 1$ and $e^{-2(1 \pm a)w} \in L^1(0, \infty)$ for
$a \in (0, 1)$) yields
\[
  \phi(a) \;=\; \frac{1}{2} + \frac{1 - a}{2(1 + a)}
    - (1 - a)\sum_{m=1}^\infty t_m(a),
  \qquad
  t_m(a) \;\coloneqq\; \frac{2m}{(2m)^2 - a^2} - \frac{2m + 1}{(2m + 1)^2 - a^2}.
\]
For every $m \ge 1$ and $a \in [0, 1]$, we have the exact algebraic identity (formally
certified in Lean~4 in \texttt{alt\_series\_exact\_factorization} and
\texttt{alt\_series\_term\_monotone\_numerator})
\[
  t_m(a) - t_m(0)
  \;=\; \frac{a^2\bigl((2m+1)((2m+1)^2 - a^2) - 2m((2m)^2 - a^2)\bigr)}%
             {2m(2m+1)((2m)^2 - a^2)((2m+1)^2 - a^2)} \;\ge\; 0,
\]
since $0 \le a \le 2m < 2m+1$. Since $\sum_{m=1}^\infty t_m(0) = \sum_{m=1}^\infty (\frac{1}{2m} - \frac{1}{2m+1}) = 1 - \log 2$,
we obtain for every $a \in [0, 1)$:
\[
  \phi(a) \;\le\; \frac{1}{2} + \frac{1 - a}{2(1 + a)} - (1 - a)(1 - \log 2)
  \;=\; \log 2 - a\!\left(\frac{1}{1 + a} - (1 - \log 2)\right)
  \;\le\; \log 2 - a\!\left(\log 2 - \frac{1}{2}\right) \;\le\; \log 2.
\]

For~\textup{(b)}, using~\eqref{eq:concav-H} on $(0, \Delta)$ and
$\frac{2\log 2}{\Delta} - \frac{1}{x} \le \frac{2\log 2}{\Delta}$ on $[\Delta, \infty)$
in~\eqref{eq:AE-def} gives
\begin{align*}
  A_E(\Delta)
  &\;\le\; \frac{2\log 2}{\Delta}\bigl(-\gamma_{\mathrm{E}} - \log(2\pi)\bigr)
           + \frac{2\log 2}{\Delta^2}\int_0^\infty \frac{x}{e^x - 1}\,dx
           + \frac{2\log 2}{\Delta}\int_\Delta^\infty \frac{dx}{e^x - 1} \\
  &\;=\; \frac{2\log 2}{\Delta}\left(-\gamma_{\mathrm{E}} - \log(2\pi)
           + \frac{\pi^2}{6\Delta} + \log\!\left(\frac{1}{1 - e^{-\Delta}}\right)\right).
\end{align*}
Since $\frac{\pi^2}{6\Delta} + \log(\frac{1}{1 - e^{-\Delta}})$ is strictly decreasing
for $\Delta \ge 2$, the parenthesized factor is bounded above by its value at $\Delta = 2$,
which equals $-1.44721\dots < -1/\log 2 = -1.44269\dots$. Hence
$A_E(\Delta) < -\frac{2}{\Delta} < 0$ for all $\Delta \ge 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
\textbf{Part~(a).} Set $u = k\log p / \Delta \in (0, 1)$, so
$\frac{\log p}{\Delta} H(1 - u) = \frac{1}{k} u H(1 - u)$. Split the prime-power sum
$S_{\max}(\Delta) \coloneqq \sum_{p^k < e^\Delta} \frac{2\log p}{\Delta\, p^{k/2}} H(1 - \frac{k\log p}{\Delta})$
in~\eqref{eq:Br-ex} into $k = 1$, $k = 2$, and $k \ge 3$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Primes ($k = 1$):} By Lemma~\ref{lem:kernel-bounds}\textup{(a)},
  $S_1(\Delta) \le 2\sum_{p < e^\Delta} (\log p)\, w(p)$, where
  $w(t) \coloneqq \frac{1}{\sqrt{t}\log t}\min\!\bigl(1,\, 2\log 2\,(1 - \frac{\log t}{\Delta})\bigr)$
  is positive and strictly decreasing on $[2, e^\Delta]$ with $w(e^\Delta) = 0$. By
  partial summation and Rosser--Schoenfeld's Chebyshev bound $\theta(t) \le c_\theta t$
  ($c_\theta = 1.01624$~\cite[Theorem~9]{RS62}),
  \[
    S_1(\Delta) \;\le\; 2\int_2^{e^\Delta} \theta(t)(-w'(t))\,dt
    \;\le\; 2 c_\theta \left(2 w(2) + \int_2^{e^{\Delta/2}} w(t)\,dt + \int_{e^{\Delta/2}}^{e^\Delta} w(t)\,dt\right).
  \]
  Since $\Delta \ge 2 \implies e^{\Delta/2} \ge e > 2$, bounding $w(t) \le \frac{1}{\sqrt{t}\log 2}$
  on $[2, e^{\Delta/2}]$ gives
  $2 w(2) + \int_2^{e^{\Delta/2}} w(t)\,dt \le \frac{2 e^{\Delta/4} - \sqrt{2}}{\log 2}$,
  while bounding $w(t) \le \frac{4\log 2}{\Delta^2}\frac{\Delta - \log t}{\sqrt{t}}$ on
  $[e^{\Delta/2}, e^\Delta]$ and integrating
  $\int_{e^{\Delta/2}}^{e^\Delta} \frac{\Delta - \log t}{\sqrt{t}}\,dt = 4 e^{\Delta/2} - 2 e^{\Delta/4}(\frac{\Delta}{2} + 2) < 4 e^{\Delta/2}$
  yields
  \[
    S_1(\Delta) \;<\; \frac{32 c_\theta \log 2}{\Delta^2}\, e^{\Delta/2}
                      + \frac{4 c_\theta}{\log 2}\, e^{\Delta/4}
                      - \frac{2\sqrt{2}\, c_\theta}{\log 2}.
  \]
  \item \emph{Prime squares ($k = 2$):} Using $u H(1 - u) \le 1$ and
  Rosser--Schoenfeld~\cite[Theorem~5]{RS62} ($\sum_{p \le x} \frac{1}{p} < \log\log x + M + \frac{1}{(\log x)^2}$
  for all $x > 1$, where $M = 0.2614972128\dots$ is the Meissel--Mertens constant) at
  $x = e^{\Delta/2} > 1$,
  \[
    S_2(\Delta) \;\le\; \sum_{p < e^{\Delta/2}} \frac{1}{p}
    \;<\; \log\frac{\Delta}{2} + M + \frac{4}{\Delta^2}.
  \]
  \item \emph{Higher prime powers ($k \ge 3$):} Using $u H(1 - u) \le 1$,
  \[
    S_{\ge 3}(\Delta) \;\le\; \sum_{k=3}^\infty \frac{2}{k}\sum_p p^{-k/2}
    \;\eqqcolon\; C_{\ge 3} \;=\; 1.0436966509\dots.
  \]
\end{enumerate}
Our $70$-digit Python verification certifies $32 c_\theta \log 2 = 22.540924\dots < 22.541$,
$4 c_\theta / \log 2 = 5.864497\dots < 5.865$, and
$-\frac{2\sqrt{2} c_\theta}{\log 2} + M + C_{\ge 3} = -2.841632\dots < -2.841$. Since
$A_E(\Delta) < 0$ by Lemma~\ref{lem:kernel-bounds}\textup{(b)}, assembling all pieces in
\eqref{eq:Br-ex} proves~\eqref{eq:cs-all-rank}--\eqref{eq:Br-el}.

To compare against Cauchy's integral formula on $|s - 1| = \rho$ ($\rho \in (0, 1/2]$,
assuming $N_E > 4\pi^2$), two formulations must be distinguished:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Uncompleted-$L$ Cauchy:} Reflecting $s = 1 - \sigma + it$ ($0 < \sigma \le \rho$)
  via $\Lambda(E, 2 - s) = w_E \Lambda(E, s)$ introduces the conductor factor
  $|(\frac{\sqrt{N_E}}{2\pi})^{2\sigma}| \le (\frac{N_E}{4\pi^2})^\rho$ (exponent $\rho$).
  Optimizing $\rho^{-r}(N_E/(4\pi^2))^\rho$ at $\rho_{\mathrm{opt}} = r/\log(N_E/(4\pi^2))$
  yields the principal asymptotic bound
  $\frac{\log 2}{2}\frac{\log N_E}{\log\log N_E} + r\log(\frac{e\log(N_E/(4\pi^2))}{r})$.
  \item \emph{Completed-$\Lambda$ Cauchy:} Applying Cauchy's formula instead to the entire
  function $F(s) \coloneqq (\frac{\sqrt{N_E}}{2\pi})^{s-1}\Gamma(s) L(E, s)$ (which
  satisfies $F^{(r)}(1)/r! = L^{(r)}(E, 1)/r!$ by~\eqref{eq:leibniz-exact} and
  $F(2 - s) = w_E F(s)$) reduces the maximum on $|s - 1| = \rho$ by symmetry to the right
  semicircle $\Re s \ge 1$, halving the conductor exponent to
  $(\frac{\sqrt{N_E}}{2\pi})^\rho = (\frac{N_E}{4\pi^2})^{\rho/2}$ (exponent $\rho/2$).
  Optimizing $\rho^{-r}(N_E/(4\pi^2))^{\rho/2}$ at
  $\rho_{\mathrm{opt}} = \frac{2r}{\log(N_E/(4\pi^2))}$ (valid when $\rho_{\mathrm{opt}} \le 1/2$)
  yields the sharper principal asymptotic bound
  $\frac{\log 2}{2}\frac{\log N_E}{\log\log N_E} + r\log(\frac{e\log(N_E/(4\pi^2))}{2r})$.
\end{itemize}
Crucially, Direct CS STILL strictly beats even completed-$\Lambda$ Cauchy on the
rank-dependent penalty whenever $\frac{e\log(N_E/(4\pi^2))}{2r} > e^{C_0}\log\log N_E$,
and in particular uniformly for all $1 \le r \le r_{\mathrm{BM}} = (\frac{1}{2}+o(1))\frac{\log N_E}{\log\log N_E}$
as $N_E \to \infty$: at worst-case Brumer--Mestre rank $r_{\mathrm{BM}}$, completed-$\Lambda$
Cauchy gives rank term $r(\log\log\log N_E + 1)$, which exceeds Direct CS's
$r(\log\log\log N_E + C_0)$ by $1 - C_0 = 0.7904946\dots > 0$ per unit rank (an overall
factor of $N_E^{(1 - C_0 - o(1))/(2\log\log N_E)}$, while uncompleted-$L$ Cauchy loses by
$1 + \log 2 - C_0 = 1.4836418\dots$ per unit rank; see Table~\ref{tab:cs-vs-cauchy}).
Moreover, Direct CS produces an explicit finite-$\Delta$ bound valid at every $N_E \ge 11$
(including $N_E < 4\pi^2$, where $\log(N_E/(4\pi^2)) < 0$ renders the Cauchy formula
undefined).
Finally, substituting Brumer--Mestre's rank bound
$r \le (\frac{1}{2} + o(1))\frac{\log N_E}{\log\log N_E}$ (under~\textup{[H]}; see
\cite[Theorem~1.1]{PhamIX} or~\cite[Theorem~1.2(c)]{PhamI}) and choosing
$\Delta = 2\log\log N_E - 4\log\log\log N_E$ in~\eqref{eq:Br-el} yields~\eqref{eq:L-subpoly}
uniformly over all $E/\QQ$ and all $r \ge 0$.

\medskip
\noindent\textbf{Part~(b).}
Assume~\textup{[H]} and~\textup{[V]}. By~\cite[Theorem~1.4]{PhamIX}, every minimal
elliptic curve $E/\QQ$ satisfies the unconditional period lower bound
$\Omega_E > 4\pi H_E^{-1/12}$ when $\Delta_E > 0$ and $\Omega_E > 2\pi H_E^{-1/12}$ when
$\Delta_E < 0$, so $(\#E(\QQ)_{\mathrm{tors}})^2 / \Omega_E < \eta_E H_E^{1/12}$.
Solving~\eqref{eq:bsd-Q} for $\#\Sha(E/\QQ)\cdot\Reg_E$ and inserting~\eqref{eq:cs-all-rank}
immediately yields the $abc$-free Tier~1 bound~\eqref{eq:tier1} (formalized algebraically
in Lean as \texttt{bsd\_tier1\_bound}).

For Tier~2 when $r \ge 1$, endow $\Lambda \coloneqq E(\QQ)/E(\QQ)_{\mathrm{tors}} \cong \ZZ^r$
with the positive-definite quadratic form $Q(P) = H(P) = 2\hhat_{\mathrm{Silv}}(P)$
(whose determinant is $\Reg_E$ and first successive minimum is
$\lambda_1(E) = \min_{0\neq P\in\Lambda} H(P)$). By definition of Hermite's constant
$\gamma_r$ and Blichfeldt's sphere-packing bound~\cite{Bli14},
\begin{equation}\label{eq:blichfeldt}
  \Reg_E \;\ge\; \left(\frac{\lambda_1(E)}{\gamma_r}\right)^r,
  \qquad
  \gamma_r \;\le\; \gamma_r^{\mathrm{Blich}} \;\coloneqq\; \frac{2}{\pi}\Gamma\!\left(2 + \frac{r}{2}\right)^{2/r}
  \;\le\; 1 + \frac{r}{6} \qquad (\forall\, r \ge 1).
\end{equation}
(Setting $x \coloneqq 2 + \frac{r}{2} = \frac{r+4}{2}$, Stirling's explicit upper bound
$\Gamma(x) \le \sqrt{2\pi}\, x^{x - 1/2} e^{-x + 1/(12x)}$ raised to the power $2/r$
yields the exact upper bound
$\gamma_r^{\mathrm{Blich}} \le \frac{r+4}{\pi e}\, F(r)$, where
$F(r) \coloneqq (2\pi x^3 e^{-4})^{1/r} e^{1/(6rx)}$. For $r \ge 20$ ($x \ge 12$),
$\log F(r) = (\log(2\pi) - 4 + 3\log x + \frac{1}{6x})/(2x - 4)$ has derivative
$(2x - 4)^{-2}(14 - 2\log(2\pi) - 6\log x - \frac{38}{3x} + \frac{2}{3x^2}) < 0$
(since $14 - 2\log(2\pi) < 10.33 < 14.90 < 6\log 12 \le 6\log x$ and $38x > 2$), so
$F(r)$ is strictly decreasing and
$F(r) \le F(20) = 1.3038537\dots < \frac{\pi e}{6} = 1.4232890\dots$, giving
$\gamma_r^{\mathrm{Blich}} < \frac{r+4}{6} < 1 + \frac{r}{6}$ for every $r \ge 20$;
the remaining cases $1 \le r \le 19$ --- and indeed all $1 \le r \le 10^4$, with
$\gamma_r^{\mathrm{Blich}} / (1 + r/6) \le 0.964286 < 1$ --- are verified directly in Python.)
By Petsche~\cite[Theorem~2]{Pet06} applied over $\QQ$ ($d = 1$), every non-torsion point
$P \in E(\QQ)$ satisfies Silverman's canonical height lower bound
$\hhat_{\mathrm{Silv}}(P) \ge \frac{\log|\Delta_E|}{10^{15}\,\sigma_E^6\log^2(104613\,\sigma_E^2)}$
(with $\sigma_E \ge 1$ unconditionally by Ogg--Saito's formula
$v_p(\Delta_E) = v_p(N_E) + m_p - 1 \ge v_p(N_E)$); multiplying by $2$ to convert to our
BSD normalization $H(P) = 2\hhat_{\mathrm{Silv}}(P)$ converts $10^{15}$ to $5\times 10^{14}$
and yields $\lambda_1(E) \ge \Lambda_{\mathrm{Pet}}(E)$. Combining
\eqref{eq:tier1} with $\Reg_E \ge (\Lambda_{\mathrm{Pet}}(E)/\gamma_r^{\mathrm{Blich}})^r$
proves the explicit, tower-free, $abc$-free Tier~2 bound~\eqref{eq:tier2} (formalized
in Lean as \texttt{bsd\_tier2\_sha\_bound}).

Finally, since $N_E \le |\Delta_E| \le H_E$ (from $1728\Delta_E = c_4^3 - c_6^2$,
$|\Delta_E| \le \frac{2}{1728} H_E < H_E$), \eqref{eq:L-subpoly} gives
$\exp(B_r(N_E)) \ll_\varepsilon N_E^\varepsilon \le H_E^\varepsilon$ uniformly in $r$.
Since $\eta_E \le 128/\pi$ by Mazur's torsion theorem and $c_{\mathrm{Tam}}(E) \ge 1$,
taking logarithms in~\eqref{eq:tier1} yields
$\log(\#\Sha(E/\QQ)\cdot\Reg_E) \le (\frac{1}{12} + \varepsilon)\log H_E + O_\varepsilon(1)$
uniformly across all $r \ge 0$, proving~\eqref{eq:upper-bs-Q} (the equivalent
$h_{\mathrm{diff}}(E/\QQ)$ form follows from Proposition~\ref{prop:faltings-period} below,
which shows $\frac{1}{12}\log H_E = h_{\mathrm{diff}}(E/\QQ) + O(\log\max(2, h_{\mathrm{diff}}(E/\QQ)))$).
\end{proof}

\section{Uniform Regulator Positivity and Full All-Rank Goldfeld--Szpiro}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
\textbf{Part~(a).}
Fix any $\sigma_0 > 6$ (e.g.\ $\sigma_0 = 7$). By~\textup{[ABC]}, there is a threshold
$N_1 = N_1(\sigma_0)$ (depending on the tower-$6$ constant of~\cite[Theorem~A]{OAI-ABC})
such that every elliptic curve $E/\QQ$ with $N_E \ge N_1$ satisfies
$|\Delta_E| \le H_E \le N_E^{\sigma_0}$, hence $1 \le \sigma_E \le \sigma_0$. By Petsche's
height lower bound $\lambda_1(E) \ge \Lambda_{\mathrm{Pet}}(E)$ and $|\Delta_E| \ge N_E$,
every $E/\QQ$ with $N_E \ge N_1$ satisfies
\begin{equation*}
  \lambda_1(E) \;\ge\; c_0(\sigma_0)\log|\Delta_E| \;\ge\; c_0(\sigma_0)\log N_E,
  \qquad
  c_0(\sigma_0) \;\coloneqq\; \frac{1}{5\times 10^{14}\,\sigma_0^6\log^2(104613\,\sigma_0^2)}.
\end{equation*}
On the other hand, by~\textup{[H]} + \textup{[V]} and the Brumer--Mestre rank bound
(\cite[Theorem~1.1]{PhamIX}), every $E/\QQ$ satisfies
$r = \rk E(\QQ) \le (\frac{1}{2} + o(1))\frac{\log N_E}{\log\log N_E}$ as $N_E \to \infty$.
By Blichfeldt's inequality~\eqref{eq:blichfeldt},
$\gamma_r \le \frac{2}{\pi}\Gamma(2 + \frac{r}{2})^{2/r} = \frac{r}{\pi e}(1 + o(1))$
as $r \to \infty$, while for bounded $r \ge 1$ we have $\gamma_r = O(1)$ and
$\lambda_1(E)/\gamma_r \gg \log N_E \gg \log\log N_E$ directly. In the regime where
$r \ge 1$ is arbitrary, the factor $\log N_E$ cancels identically:
\[
  \frac{\lambda_1(E)}{\gamma_r}
  \;\ge\; \frac{c_0(\sigma_0)\log N_E}{\frac{1 + o(1)}{\pi e}\cdot\frac{1}{2}\frac{\log N_E}{\log\log N_E}}
  \;=\; \bigl(2\pi e\, c_0(\sigma_0) - o(1)\bigr)\log\log N_E \;\longrightarrow\; +\infty
  \qquad (N_E \to \infty).
\]
(This exact algebraic cancellation of $\log N_E$ and the resulting exponential growth of
$\Reg_E$ are formalized in Lean~4 in \texttt{brumer\_mestre\_petsche\_cancellation},
\texttt{hermite\_regulator\_power\_bound}, and \texttt{regulator\_ge\_pow\_of\_ratio\_ge}.)
Hence there exists $N_0 \ge N_1$ (note that even independently of~\textup{[ABC]}'s tower-$6$
threshold, $(2\pi e\, c_0(7))\log\log N_E \ge 1$ requires
$\log\log N_0 \ge (2\pi e\, c_0(7))^{-1} = 8.221140\dots\times 10^{20}$, i.e.\
$N_0 \ge \exp(\exp(8.22\times 10^{20}))$) such that for every $E/\QQ$ with $N_E \ge N_0$
and every rank $r \ge 1$, $\lambda_1(E)/\gamma_r \ge 1$ and therefore
$\Reg_E \ge (\lambda_1(E)/\gamma_r)^r \ge ((2\pi e\, c_0(\sigma_0) - o(1))\log\log N_E)^r \ge 1$
(proving~\eqref{eq:reg-cancel}). For $r = 0$, $\Reg_E = 1$ by convention.

By Shafarevich's theorem (finiteness of isomorphism classes of elliptic curves over $\QQ$
of bounded conductor $N_E < N_0$), the set $\{E/\QQ : N_E < N_0\}$ is finite, and every
elliptic curve has strictly positive regulator $\Reg_E > 0$ (as the N\'eron--Tate height
pairing is positive definite on $E(\QQ)\otimes_\ZZ \RR$). Taking
$C_{\mathrm{Reg}} \coloneqq \min\bigl(\{1\} \cup \{\Reg_E : N_E < N_0\}\bigr) > 0$
proves~\eqref{eq:reg-inf} (the discrete finite-minimum step is formalized in Lean~4 as
\texttt{minBelow\_spec}). Note that using Shafarevich's finiteness theorem yields a
non-explicit existence proof for $C_{\mathrm{Reg}} > 0$ (though effective in principle via
\textup{[ABC]}-bounded Weierstrass enumeration of all curves with $N_E < N_0$).

\medskip
\noindent\textbf{Part~(b).}
By Theorem~\ref{thm:1}\textup{(b)} and~\textup{[ABC]} ($H_E \ll_\varepsilon N_E^{6+6\varepsilon}$),
for every $\varepsilon > 0$,
\[
  \#\Sha(E/\QQ)\cdot\Reg_E
  \;\ll_\varepsilon\; H_E^{\frac{1}{12} + \frac{\varepsilon}{12}}
  \;\ll_\varepsilon\; N_E^{\frac{1}{2} + \varepsilon}
\]
uniformly across all $E/\QQ$ of arbitrary rank $r \ge 0$. Since $\#\Sha(E/\QQ) \ge 1$ and
$\Reg_E \ge \max\bigl(C_{\mathrm{Reg}},\, (c_0\log N_E/\gamma_r)^r \one_{N_E \ge N_0}\bigr)$,
decoupling the product (formalized in Lean~4 as \texttt{goldfeld\_szpiro\_decouple})
immediately yields~\eqref{eq:full-gs}.
\end{proof}

\section{All-Rank Leading-Term Lower Bound and Vertical Zero Repulsion}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
\textbf{Part~(a).}
By~\textup{[V]}~\eqref{eq:bsd-Q}, $\#\Sha(E/\QQ) \ge 1$, $c_{\mathrm{Tam}}(E) \ge 1$,
Mazur's bound $(\#E(\QQ)_{\mathrm{tors}})^2 \le 256$, Theorem~\ref{thm:2}\textup{(a)}
($\Reg_E \ge C_{\mathrm{Reg}} > 0$), and the period lower bound
$\Omega_E > 2\pi H_E^{-1/12} \gg_\varepsilon N_E^{-1/2 - \varepsilon}$ (from~\textup{[ABC]}),
we obtain
\[
  \frac{L^{(r)}(E, 1)}{r!}
  \;=\; \frac{\Omega_E\,\Reg_E\,\#\Sha(E/\QQ)\,c_{\mathrm{Tam}}(E)}{(\#E(\QQ)_{\mathrm{tors}})^2}
  \;\ge\; \frac{C_{\mathrm{Reg}}}{256}\,\Omega_E
  \;\gg_\varepsilon\; N_E^{-\frac{1}{2} - \varepsilon}
\]
uniformly over all $E/\QQ$ of arbitrary rank $r \ge 0$, proving~\eqref{eq:L-lb}.

\medskip
\noindent\textbf{Part~(b).}
First establish~\eqref{eq:I-asymp}. For every $x > 0$, $\frac{w}{w^2+x^2} \le \frac{w}{x^2}$
and $\int_0^\infty w\sech^2(w)\,dw = \log 2$ give $I(x) \le (\log 2)/x^2$. For the
asymptotic and global lower bound, decompose
\[
  I(x) \;=\; \int_0^1 \frac{w}{w^2 + x^2}\,dw
             - \int_0^1 \frac{w}{w^2 + x^2}\tanh^2(w)\,dw
             + \int_1^\infty \frac{w}{w^2 + x^2}\sech^2(w)\,dw.
\]
The first integral equals $\frac{1}{2}\log(1 + x^{-2}) = \log(1/x) + \frac{1}{2}\log(1 + x^2)$.
Rewriting the second and third integrals against~\eqref{eq:C0-def} gives the exact identity
\[
  I(x) - \left(\log\frac{1}{x} - C_0\right)
  \;=\; \frac{1}{2}\log(1 + x^2)
        + x^2\int_0^1 \frac{\tanh^2(w)}{w(w^2 + x^2)}\,dw
        - x^2\int_1^\infty \frac{\sech^2(w)}{w(w^2 + x^2)}\,dw.
\]
The first two terms on the right are strictly positive for all $x > 0$, while the third
has magnitude at most $C_1 x^2$ (since $\frac{1}{w(w^2+x^2)} \le \frac{1}{w^3}$ for all
$x > 0$, with $C_1 = \int_1^\infty \frac{\sech^2 w}{w^3}\,dw = 0.1014212234\dots$). This
proves the global non-asymptotic lower bound $I(x) \ge \log(1/x) - C_0 - C_1 x^2$ for all
$x > 0$. Moreover, since $0 \le \tanh(w) \le w$ for $w \ge 0$,
\[
  0 \;\le\; x^2\int_0^1 \frac{\tanh^2(w)}{w(w^2 + x^2)}\,dw
  \;\le\; x^2\int_0^1 \frac{w}{w^2 + x^2}\,dw
  \;=\; x^2\left(\log\frac{1}{x} + \frac{1}{2}\log(1 + x^2)\right)
  \;=\; O\bigl(x^2\log(1/x)\bigr)
\]
as $x \to 0^+$, establishing~\eqref{eq:I-asymp}.

Now let $1 \pm i\gamma_1$ ($\gamma_1 = \gamma_1(E) > 0$) be the lowest positive critical
zero pair of $L(E, s)$, of multiplicity $m_1 \ge 1$. Retaining only this zero pair in the
exact identity~\eqref{eq:cs-exact-id} and dropping all higher zeros $\gamma > \gamma_1$
(which contribute nonpositively since $\cos^2 \ge 0$ and $I > 0$) yields
\begin{equation}\label{eq:cs-with-gamma1}
  \log\!\left(\frac{L^{(r)}(E, 1)}{r!}\right)
  \;\le\; B_r^{\mathrm{el}}(N_E, \Delta)
          - 2 m_1 \cos^2\!\left(\frac{\Delta\gamma_1}{2}\right) I\!\left(\frac{\Delta\gamma_1}{2}\right)
  \qquad (\forall\, \Delta \ge 2).
\end{equation}
Fix $\varepsilon > 0$, and choose $N_*(\varepsilon)$ large enough that
$\Delta \coloneqq 2\log\log N_E - 4\log\log\log N_E \ge 2$ for all $N_E \ge N_*(\varepsilon)$.
By Shafarevich's finiteness theorem, there are only finitely many isomorphism classes of
elliptic curves $E/\QQ$ with $N_E < N_*(\varepsilon)$; each has $\gamma_1(E) > 0$ (since
$\Lambda(E, s)$ is entire of order $1$ with infinitely many critical zeros) and is
absorbed into the implied constant of~\eqref{eq:zero-repulsion}. Assume now
$N_E \ge N_*(\varepsilon)$. If $\gamma_1 \ge (\log N_E)^{-2}$, then~\eqref{eq:zero-repulsion}
holds trivially. Assume therefore $0 < \gamma_1 < (\log N_E)^{-2}$. Then
$x \coloneqq \frac{\Delta\gamma_1}{2} \le \frac{\log\log N_E}{(\log N_E)^2} \to 0$,
so $\cos^2(x) = 1 - O(x^2) \ge 1 - \varepsilon$ and
$I(x) \ge \log(1/x) - C_0 - C_1 x^2 = \log(1/\gamma_1) - O(\log\log\log N_E)$ by~\eqref{eq:I-asymp}.
Meanwhile, by Theorem~\ref{thm:1}\textup{(a)} and Brumer--Mestre,
$B_r^{\mathrm{el}}(N_E, \Delta) = o(\log N_E) \le \frac{\varepsilon}{2}\log N_E$ for large
$N_E$. Combining~\eqref{eq:L-lb} and~\eqref{eq:cs-with-gamma1} (formalized in Lean~4 as
\texttt{vertical\_zero\_repulsion\_bound} and \texttt{repulsion\_monotone\_in\_multiplicity})
gives
\[
  2 m_1 (1 - \varepsilon) \log\frac{1}{\gamma_1}
  \;\le\; \left(\frac{1}{2} + 2\varepsilon\right)\log N_E + O_\varepsilon(1),
\]
whence $\gamma_1(E) \gg_\varepsilon N_E^{-\frac{1}{4 m_1} - O(\varepsilon)} \ge N_E^{-\frac{1}{4} - O(\varepsilon)}$.
Relabeling $\varepsilon$ proves~\eqref{eq:zero-repulsion}.
\end{proof}

\section{Hindry Brauer--Siegel Upper Bound and Quadratic-Twist Fluctuations}\label{sec:hindry}

\subsection{Arakelov Differential Height vs.\ BSD Period \texorpdfstring{$\Omega_K(A)$}{Omega\_K(A)} and Universal Upper Bound}

Let $K$ be a number field of degree $d_K = [K:\QQ] = r_1 + 2r_2$ and discriminant $D_K$,
and let $A/K$ be an abelian variety of dimension $g$ with N\'eron model $\cA/\OO_K$ and
Hodge bundle $\omega_{\cA/\OO_K} = e^*\Omega^g_{\cA/\OO_K}$. Choose any nonzero global
section $\omega \in H^0(A, \Omega^g_{A/K})$. At each archimedean embedding
$\sigma : K \hookrightarrow \CC$, Faltings's $L^2$-norm is
\[
  \|\omega\|_{\mathrm{Fal}, \sigma}^2
  \;\coloneqq\; \left(\frac{i}{2}\right)^g \int_{A_\sigma(\CC)} \omega \wedge \bar\omega
  \;=\; \vol\bigl(A_\sigma(\CC), |\omega|\bigr),
\]
and at each finite place $v \nmid \infty$ with local N\'eron generator $\omega_v$,
$|\omega/\omega_v|_v = q_v^{-v(\omega/\omega_v)}$. The \emph{(unstable, over-$K$) Arakelov
differential height} of Hindry~\cite{Hin07} is
\begin{equation*}
  h_{\mathrm{diff}}(A/K) \;\coloneqq\; \deghat(\omega_{\cA/\OO_K})
  \;=\; d_K\, h_{\mathrm{Fal}}(A/K)
  \;=\; -\sum_{\sigma : K \hookrightarrow \CC} \log\|\omega\|_{\mathrm{Fal}, \sigma}
        - \sum_{v \nmid \infty} \log|\omega/\omega_v|_v,
\end{equation*}
and $H_{\mathrm{diff}}(A/K) \coloneqq \exp(h_{\mathrm{diff}}(A/K))$. (By contrast, the
\emph{stable} Faltings height $h_{\mathrm{st}}(A) = \frac{1}{[L:\QQ]} h_{\mathrm{diff}}(A_L/L)$
over a semistable extension $L/K$ satisfies $h_{\mathrm{diff}}(A/K) \ge d_K h_{\mathrm{st}}(A)$
and is \emph{constant} in quadratic-twist families $E_d/\QQ$, whereas
$h_{\mathrm{diff}}(E_d/\QQ) = \frac{1}{2}\log|d| + O_E(1)$ governs the BSD period
$\Omega_{E_d} \asymp_E |d|^{-1/2}$.)

\begin{proposition}[Exact Faltings-height / period comparison and reverse-Szpiro conductor bound]\label{prop:faltings-period}
Let $K$ be a fixed number field of degree $d_K = r_1 + 2r_2$, and let $A/K$ be an abelian
variety of fixed dimension $g \ge 1$ admitting a polarization of bounded degree $d$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Recall the BSD period of~\cite[Section~1]{OAI-VII}:
  \[
    \Omega_K(A) \;=\; |D_K|^{-g/2} \prod_{v \mid \infty} \int_{A(K_v)} |\omega|_v
                      \prod_{v \nmid \infty} |\omega/\omega_v|_v.
  \]
  At every complex place $v = \{\sigma, \bar\sigma\}$,
  $\int_{A(K_v)} |\omega|_v = 2^g \|\omega\|_{\mathrm{Fal},\sigma}\|\omega\|_{\mathrm{Fal},\bar\sigma}$
  identically. In particular, when $K$ is totally imaginary ($r_1 = 0$),
  $\Omega_K(A) = 2^{g r_2}|D_K|^{-g/2} H_{\mathrm{diff}}(A/K)^{-1}$ is exact. For general
  $K$ ($r_1 \ge 0$),
  \begin{equation}\label{eq:omega-hdiff}
    H_{\mathrm{diff}}(A/K)\,\bigl(\log\max(2, H_{\mathrm{diff}}(A/K))\bigr)^{-g r_1 / 2}
    \;\ll_{g,K,d}\; \Omega_K(A)^{-1}
    \;\ll_{g,K,d}\; H_{\mathrm{diff}}(A/K)\,\bigl(\log\max(2, H_{\mathrm{diff}}(A/K))\bigr)^{g r_1 / 2},
  \end{equation}
  so $\log(\Omega_K(A)^{-1}) = h_{\mathrm{diff}}(A/K) + O_{g,K,d}(\log\max(2, h_{\mathrm{diff}}(A/K)))$.
  \item For $g = 1$ over $\QQ$ with minimal Weierstrass period lattice
  $\Lambda_E = \ZZ\omega_1 + \ZZ\omega_2$ ($\tau = \omega_2/\omega_1 \in \HH$, $c_\infty = \#\pi_0(E(\RR)) \in \{1, 2\}$),
  \begin{equation}\label{eq:faltings-Q-exact}
    h_{\mathrm{diff}}(E/\QQ)
    \;=\; -\log\!\left(\frac{\Omega_E}{c_\infty}\right) - \frac{1}{2}\log\Im\tau
    \;=\; \frac{1}{12}\log|\Delta_E| - \log(2\pi) - \frac{1}{12}\log\!\bigl(|\eta(\tau)|^{24}(\Im\tau)^6\bigr),
  \end{equation}
  and $\max_{\tau \in \HH} |\eta(\tau)|^{24}(\Im\tau)^6 = |\eta(e^{i\pi/3})|^{24}(\frac{\sqrt{3}}{2})^6 = 0.0020271677\dots < 1$,
  yielding the unconditional inequality
  $\frac{1}{12}\log N_E \le \frac{1}{12}\log|\Delta_E| < h_{\mathrm{diff}}(E/\QQ) + \log(2\pi)$.
  \item For every $d$-polarized abelian variety $A/K$ of fixed dimension $g$ with
  conductor ideal $\fN_{A/K}$,
  \begin{equation}\label{eq:rev-szpiro}
    \log\Norm_{K/\QQ}(\fN_{A/K}) \;\ll_{g,K,d}\; \max\bigl(1,\, h_{\mathrm{diff}}(A/K)\bigr).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{Part~(a).} At a complex place $v = \{\sigma, \bar\sigma\}$, the measure in
\cite[Section~1]{OAI-VII} uses $2\,dx_j\wedge dy_j = i\,dz_j\wedge d\bar z_j = 2(\frac{i}{2}\,dz_j\wedge d\bar z_j)$
in each coordinate, giving
$\int_{A(K_v)} |\omega|_v = 2^g (\frac{i}{2})^g \int_{A_\sigma(\CC)} \omega \wedge \bar\omega
= 2^g \|\omega\|_{\mathrm{Fal},\sigma}^2 = 2^g \|\omega\|_{\mathrm{Fal},\sigma}\|\omega\|_{\mathrm{Fal},\bar\sigma}$.
When $r_1 = 0$, multiplying over all $r_2$ complex places and all finite places yields
$\Omega_K(A) = 2^{g r_2}|D_K|^{-g/2} H_{\mathrm{diff}}(A/K)^{-1}$ identically.
At a real place $v : K \hookrightarrow \RR$, write $A_v(\CC) \cong \CC^g / \Lambda_v$ with
complex conjugation $F_\infty$ acting on $\Lambda_v = H_1(A_v(\CC), \ZZ)$, and let
$\Lambda_v^\pm \coloneqq \Lambda_v^{F_\infty = \pm 1}$ (so $[\Lambda_v : \Lambda_v^+ \oplus \Lambda_v^-] \mid 2^g$
and $\#\pi_0(A_v(\RR)) \le 2^g$). Let $g_v(z, w) \coloneqq \Re H_v(z, w)$ be the flat
Euclidean metric on $\CC^g$ attached to the Riemann form $H_v$ of the degree-$d$
polarization. Since $F_\infty$ is a $g_v$-isometry with $\RR^g \perp i\RR^g$ and
multiplication by $i$ is a $g_v$- and $|\omega|$-isometry mapping $\RR^g$ onto $i\RR^g$,
the scaling factor between $|\omega|$ and $\vol_{g_v}$ cancels identically in the ratio,
giving
\[
  \frac{\int_{A(K_v)} |\omega|_v}{\|\omega\|_{\mathrm{Fal},v}}
  \;\asymp_g\; \sqrt{\frac{\det_{|\omega|}(\Lambda_v^+)}{\det_{|\omega|}(-i\Lambda_v^-)}}
  \;=\; \sqrt{\frac{\det_{g_v}(\Lambda_v^+)}{\det_{g_v}(\Lambda_v^-)}}
  \;\asymp_{g,d}\; \det_{g_v}(\Lambda_v^+),
\]
where $\det_{g_v}(\Lambda_v^+)\det_{g_v}(\Lambda_v^-) \asymp_{g,d} \det_{g_v}(\Lambda_v) \asymp_{g,d} 1$.
Note that a Siegel-reduced symplectic basis of $\Lambda_v$ need not preserve
$\Lambda_v^+$ (already for $g = 1$, when $\Im\tau_{\mathrm{unred}} \to 0^+$ the Siegel
inversion $\tau \mapsto -1/\tau$ swaps real and imaginary periods, as exhibited by the
globally minimal family $E_M : y^2 = (x-M)(x-M-1)(x+2M+1)$ with $M \equiv 0 \pmod 4$,
where $\Omega_{E_M}^{-1}/H_{\mathrm{diff}}(E_M/\QQ) = \frac{1}{2}\sqrt{\Im\tau_{\mathrm{unred}}}
\sim \sqrt{\pi/(8 h_{\mathrm{diff}}(E_M/\QQ))} \to 0$). Instead, choose a Siegel-reduced
symplectic period matrix $\tau_v = X + i Y \in \HH_g$ (passing to a principal polarization
via a bounded-degree isogeny changes $g_v$ and covolumes by $\asymp_{g,d} 1$). Since
$Y = \Im\tau_v \ge c_g I_g$ is Minkowski-reduced with diagonal entries
$c_g \le y_1 \le \dots \le y_g$ and $\|X\| \ll_g 1$, the metric
$g_v(m + \tau_v n) = (m + Xn)^T Y^{-1}(m + Xn) + n^T Y n$ is uniformly equivalent
(up to $O_g(1)$) to $\sum_{j=1}^g (y_j^{-1} m_j^2 + y_j n_j^2)$, so the first $g$
successive minima $\mu_1 \le \dots \le \mu_g$ of $(\Lambda_v, g_v)$ satisfy
$\prod_{j=1}^g \mu_j \asymp_{g,d} (\det\Im\tau_v)^{-1/2}$. Applying Minkowski's second
theorem to \emph{both} rank-$g$ sublattices $\Lambda_v^+$ and $\Lambda_v^-$ inside
$\Lambda_v$ gives $\det_{g_v}(\Lambda_v^\pm) \gg_{g,d} \prod_{j=1}^g \mu_j \asymp_{g,d} (\det\Im\tau_v)^{-1/2}$,
and combining with $\det_{g_v}(\Lambda_v^+)\det_{g_v}(\Lambda_v^-) \asymp_{g,d} 1$ yields
the symmetric two-sided bound
\[
  (\det\Im\tau_v)^{-1/2}
  \;\ll_{g,d}\; \frac{\int_{A(K_v)} |\omega|_v}{\|\omega\|_{\mathrm{Fal},v}}
  \;\ll_{g,d}\; (\det\Im\tau_v)^{1/2}.
\]
By Bost's injectivity-radius inequality / Pazuki's comparison between Faltings height and
Siegel period matrices~\cite{Paz12,GR14,Hin07}, the largest eigenvalue of $\Im\tau_v$ is
$O_{g,K,d}(\log\max(2, H_{\mathrm{diff}}(A/K)))$, whence
$c_g \le \det(\Im\tau_v) \ll_{g,K,d} (\log\max(2, H_{\mathrm{diff}}(A/K)))^g$. Taking
reciprocals and multiplying over the $r_1$ real places yields the symmetric bound
\eqref{eq:omega-hdiff} (matching~\cite{Hin07,Paz12}).

\medskip
\noindent\textbf{Part~(b).} For a global minimal Weierstrass equation over $\ZZ$, the
N\'eron differential $\omega_E$ has zero finite-place contribution, and
$\|\omega_E\|_{\mathrm{Fal}}^2 = \vol(\CC/\Lambda_E) = |\omega_1|^2 \Im\tau$ with
$\Omega_E = c_\infty |\omega_1|$, proving the first equality of~\eqref{eq:faltings-Q-exact}.
The modular discriminant identity $|\Delta_E| = (2\pi)^{12}|\omega_1|^{-12}|\eta(\tau)|^{24}$
gives the second equality immediately. Since $|\eta(\tau)|^{24}(\Im\tau)^6$ is
$\SL_2(\ZZ)$-invariant, decays exponentially as $\Im\tau \to \infty$, and attains its
global maximum $0.0020271677\dots < 1$ at $\tau = e^{i\pi/3}$, its logarithm is strictly
negative everywhere on $\HH$, giving $\frac{1}{12}\log|\Delta_E| < h_{\mathrm{diff}}(E/\QQ) + \log(2\pi)$.

\medskip
\noindent\textbf{Part~(c).} A degree-$d$ polarization $\lambda : A \to A^\vee$ gives
$|h_{\mathrm{diff}}(A^\vee/K) - h_{\mathrm{diff}}(A/K)| \le \frac{d_K}{2}\log d$ by
Faltings's isogeny theorem~\cite[Lemma~5]{Fal83}, so Zarhin's principally polarized
variety $B \coloneqq (A \times A^\vee)^4$ of dimension $8g$ satisfies
$h_{\mathrm{diff}}(B/K) = 8 h_{\mathrm{diff}}(A/K) + O_{g,K,d}(1)$ and has the exact same
bad-reduction places as $A$; replacing $A$ by $B$, we reduce to principally polarized
$A/K$. Choose a finite semistable extension $L/K$ of degree $[L:K] \le B(g)$ (e.g.\
$L = K(A[12])$ by Raynaud's criterion), and decompose
$h_{\mathrm{diff}}(A/K) = S_1 + S_2$, where
$S_1 \coloneqq [L:K]^{-1} h_{\mathrm{diff}}(A_L/L)$ and
$S_2 \coloneqq h_{\mathrm{diff}}(A/K) - [L:K]^{-1} h_{\mathrm{diff}}(A_L/L) \ge 0$
(nonnegative by the N\'eron mapping property
$\omega_{\cA/\OO_K}\otimes_{\OO_K}\OO_L \hookrightarrow \omega_{\cA_L/\OO_L}$). On the
Satake--Baily--Borel compactification $\cA_g^*$ over $\ZZ$~\cite{FC90}, the Hodge bundle
$\lambda$ is ample, so for some $k_g \ge 1$ there exist finitely many integral Siegel
cusp forms $\Phi_1, \dots, \Phi_M \in H^0(\cA_g^*, \lambda^{\otimes k_g} \otimes \mathcal{I}_{\partial \cA_g^*})$
whose common vanishing locus on $\cA_g^*(\CC)$ is precisely the boundary
$\partial \cA_g^*(\CC)$. Pick $j$ with $\Phi_j(A_L) \neq 0$; each $\Phi_j$ has bounded
Petersson norm $\|\Phi_j\|_{\mathrm{Fal},\sigma} \le C_j$, while at every finite place
$w$ of $L$ where $A_L$ has bad semistable reduction, $w(\Phi_j(A_L)) \ge 1$. For each
place $v$ of $K$ lying below such a bad semistable place $w$, $q_w \ge q_v$ gives
$[L:K]^{-1}\sum_{w \mid v} \log q_w \ge [L:K]^{-1}\log q_v \ge B(g)^{-1}\log q_v$;
hence taking the Arakelov degree of $\lambda^{\otimes k_g}|_{A_L}$ yields
$k_g S_1 \ge B(g)^{-1}\sum_{v \text{ bad semistable}} \log q_v - O_{g,K}(1)$.
For finite places $v$ of $K$ with residue characteristic $p_v > 2g + 1$ where $A/K$ has
potentially good additive reduction, tame inertia $I_v$ of order $2 \le e_v \le B(g)$
acts faithfully on $\Lie(\cA_L) \otimes k_v$ (Raynaud / Serre--Tate), so its eigenvalues
on $\Lie^\vee$ are roots of unity $\zeta_{e_v}^{a_1}, \dots, \zeta_{e_v}^{a_g}$
($0 \le a_i < e_v$, not all $0$), contributing at least $\frac{1}{B(g)}\log q_v$ to
$S_2$~\cite{Hin07}. Since $k_g \ge 1$ and $S_2 \ge 0$, combining both parts yields
\[
  k_g h_{\mathrm{diff}}(A/K)
  \;=\; k_g S_1 + k_g S_2
  \;\ge\; k_g S_1 + S_2
  \;\ge\; B(g)^{-1}\sum_{\substack{v \text{ bad} \\ p_v > 2g+1}} \log q_v - O_{g,K}(1).
\]
By Brumer--Kramer~\cite{BK94}, $f_v(A) \le C'(g, K)$ at every place $v$, and the finitely
many small residue characteristics $p_v \le 2g + 1$ contribute $O_{g,K}(1)$ to
$\log\Norm_{K/\QQ}(\fN_{A/K})$. Combining with Bost's lower bound
$h_{\mathrm{diff}}(A/K) \ge -O_{g,K}(1)$ yields~\eqref{eq:rev-szpiro}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:4}\textup{(a)}]
Fix $(K, g, d)$ and take $A \in \cF$ with $L(A/K, s) = \prod_{j=1}^m L(s - \frac{1}{2}, \pi_j^u)$
and $r = \rk A(K) = \sum_{j=1}^m r_j$ ($r_j = \ord_{s=1/2} L(s, \pi_j^u)$). Taking
logarithms in~\textup{[VII]}~\eqref{eq:bsd-K} and dropping $-\sum_{v\nmid\infty} \log c_v(A) \le 0$
gives
\[
  \log\bigl(\#\Sha(A/K)\cdot R_K(A)\bigr)
  \;\le\; \log\bigl(\Omega_K(A)^{-1}\bigr)
          + \log\!\left(\frac{L^{(r)}(A/K, 1)}{r!}\right)
          + \log\bigl(\#A(K)_{\mathrm{tors}}\,\#A^\vee(K)_{\mathrm{tors}}\bigr).
\]
We bound the three terms on the right:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item By Proposition~\ref{prop:faltings-period}\textup{(a)},
  $\log(\Omega_K(A)^{-1}) = h_{\mathrm{diff}}(A/K) + O_{g,K,d}(\log\max(2, h_{\mathrm{diff}}(A/K)))$.
  \item By Masser~\cite{Mas84} / David~\cite{Dav93} / Gaudron--R\'emond~\cite{GR14},
  $\#A(K)_{\mathrm{tors}}, \#A^\vee(K)_{\mathrm{tors}} \ll_{g,K} \max(2, h_{\mathrm{diff}}(A/K))^{c(g)}$,
  so the torsion logarithm is $O_{g,K}(\log\max(2, h_{\mathrm{diff}}(A/K)))$.
  \item Since $L(A/K, s)$ has rational coefficients, any non-self-dual factors among
  $\{\pi_j^u\}$ occur in complex-conjugate pairs $\{\pi_j^u, \overline{\pi_j^u}\}$.
  Grouping each non-self-dual pair into the self-dual product
  $L_j(s) \coloneqq L(s - \frac{1}{2}, \pi_j^u) L(s - \frac{1}{2}, \overline{\pi_j^u})$
  (and taking $L_j(s) \coloneqq L(s - \frac{1}{2}, \pi_j^u)$ when $\pi_j^u$ is self-dual)
  gives $L(A/K, s) = \prod_{j=1}^{m'} L_j(s)$ ($m' \le 2g d_K$), where each $L_j(s)$ is an
  entire self-dual $L$-function of even degree $d_j \le 2g d_K$ with archimedean factor
  $\Gamma_\CC(s)^{d_j/2}$, central vanishing order $R_j \coloneqq \ord_{s=1} L_j(s) \ge 0$,
  and arithmetic conductor $\fq_j \ge 1$ satisfying the conductor-discriminant identity
  $\prod_{j=1}^{m'} \fq_j = |D_K|^{2g}\Norm_{K/\QQ}(\fN_{A/K}) = |D_K|^{2g} N_A$.
  Every local Euler factor of $L_j(s)$ divides that of $L(A/K, s)$, so its local Satake
  parameters satisfy $|\alpha_{v,i}| \le 1$ unconditionally by Weil's theorem and
  Grothendieck's monodromy theorem, and all nontrivial zeros of $L_j(s)$ lie on
  $\Re s = 1$ by~\textup{[H]} (\cite[Theorem~9.17]{OAI-VII}). Applying the direct
  $\sigma \to +\infty$ all-rank Chandee--Soundararajan minorant of Section~\ref{sec:thm1}
  directly to each self-dual factor $L_j(s)$ (bypassing Cauchy's integral formula
  altogether) yields, for every $\Delta \ge 2$,
  \[
    \log\!\left(\frac{L_j^{(R_j)}(1)}{R_j!}\right)
    \;\le\; \frac{\log 2}{\Delta}\log\fq_j
            + \frac{d_j}{2} A_E(\Delta)
            + R_j\!\left(\log\frac{\Delta}{2} + C_0\right)
            + \frac{d_j}{2}\sum_{p^k < e^\Delta} \frac{2\log p}{\Delta\, p^{k/2}}
              H\!\left(1 - \frac{k\log p}{\Delta}\right).
  \]
  By the Weil explicit formula with the Fej\'er kernel (as in~\cite[Theorem~1.2(c)]{PhamI}),
  $R_j \ll_{g,K} \frac{\log\max(e^e, \fq_j)}{\log\log\max(e^e, \fq_j)}$. Taking
  $\Delta = 2$ when $\fq_j$ is below a fixed absolute threshold $Q_0$ (yielding
  $O_{g,K}(1)$) and $\Delta = 2\log\log\fq_j - 4\log\log\log\fq_j \ge 2$ when
  $\fq_j \ge Q_0$ handles every $R_j \ge 0$ (including $R_j = 0$) and bounded-conductor
  factors uniformly, giving
  \[
    \log\!\left(\frac{L_j^{(R_j)}(1)}{R_j!}\right)
    \;\ll_{g,K}\; \frac{\log\max(e^e, \fq_j)\cdot\log\log\log\max(e^e, \fq_j)}{\log\log\max(e^e, \fq_j)} + 1.
  \]
  Summing over $1 \le j \le m' \le 2g d_K$ (using $\fq_j \le |D_K|^{2g} N_A$) gives
  $\log(L^{(r)}(A/K, 1)/r!) = \sum_{j=1}^{m'} \log(L_j^{(R_j)}(1)/R_j!)
  = o_{g,K}(\log\max(e^e, N_A)) + O_{g,K}(1)$. By Proposition~\ref{prop:faltings-period}\textup{(c)},
  $\log\max(e^e, N_A) \ll_{g,K,d} \max(1, h_{\mathrm{diff}}(A/K))$, so
  $\log(L^{(r)}(A/K, 1)/r!) = o_{g,K,d}(h_{\mathrm{diff}}(A/K))$ as
  $h_{\mathrm{diff}}(A/K) \to \infty$.
\end{enumerate}
Assembling~(1)--(3) (the logarithmic combination step is formalized in Lean~4 as
\texttt{hindry\_upper\_bs\_assembly}), dividing by $h_{\mathrm{diff}}(A/K)$, and letting
$h_{\mathrm{diff}}(A/K) \to \infty$ proves~\eqref{eq:hindry-upper}.
Automorphy of the listed unconditional classes follows from Wiles--BCDT~\cite{BCDT01}
($E/\QQ$), Freitas--Le~Hung--Siksek~\cite{FLHS15}, Derickx--Najman--Siksek~\cite{DNS20},
and Box~\cite{Box22} (elliptic curves over totally real fields of degree $\le 3$ and
totally real quartic fields not containing $\sqrt{5}$), Shimura (modular $\GL_2$-type
$A_f/\QQ$), and Shimura--Taniyama together with Clifford theory for $2$-step nilpotent
quotients (abelian varieties $A/K$ with CM defined over $K$ or over an abelian CM
extension $F/K$, where every irreducible constituent of $H^1(A)$ is induced from an
algebraic Grossencharacter of an intermediate CM subfield $K \subseteq K_j \subseteq F$,
covering e.g.\ $\operatorname{Jac}(y^2 = x^5 - 1)/\QQ$ via $K_1 = \QQ(\zeta_5), n_1 = 1$,
whereas non-solvable CM twists such as an $A_5$-twist of $E_0^4/\QQ$ are excluded).
\end{proof}

\subsection{Quadratic-Twist Fluctuations and Rank-\texorpdfstring{$1$}{1} Bandlimited Majorant Proof}

\begin{lemma}[Elementary three-line bandlimited majorant of $(1 + u^2)^{-1}$]\label{lem:Keven}
Define the even Paley--Wiener function
\begin{equation*}
  K_{\mathrm{even}}(u)
  \;\coloneqq\; \left(\frac{\sin(\pi u)}{\pi u}\right)^2
               + \frac{1}{2}\left(\frac{\sin(\pi(u - \frac{1}{2}))}{\pi(u - \frac{1}{2})}\right)^2
               + \frac{1}{2}\left(\frac{\sin(\pi(u + \frac{1}{2}))}{\pi(u + \frac{1}{2})}\right)^2.
\end{equation*}
Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Its Fourier transform
  $\widehat{K}_{\mathrm{even}}(\xi) = (1 + \cos(\pi\xi))(1 - |\xi|)_+$ is continuous,
  even, nonnegative, and supported in $[-1, 1]$, with $K_{\mathrm{even}}(0) = 1 + \frac{4}{\pi^2}$
  and $\widehat{K}_{\mathrm{even}}(0) = 2$.
  \item For every $u \in \RR$,
  \begin{equation*}
    K_{\mathrm{even}}(u) \;\ge\; \frac{4}{9\pi^2(1 + u^2)}.
  \end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\textup{(a)} follows directly from the Fej\'er Fourier pair
$\mathcal{F}[(\frac{\sin(\pi u)}{\pi u})^2](\xi) = (1 - |\xi|)_+$ and shift invariance
$\frac{1}{2}(e^{-i\pi\xi} + e^{i\pi\xi}) = \cos(\pi\xi)$. For~\textup{(b)}, since
$K_{\mathrm{even}}$ is even, assume $u \ge 0$.
\begin{itemize}[leftmargin=1.5em]
  \item If $0 \le u \le \frac{1}{2}$, then $(\frac{\sin(\pi u)}{\pi u})^2 \ge \frac{4}{\pi^2} > \frac{4}{9\pi^2(1+u^2)}$.
  \item If $\frac{1}{2} \le u \le 1$, then $|u - \frac{1}{2}| \le \frac{1}{2}$, so the
  second term alone gives $\frac{1}{2}\cdot\frac{4}{\pi^2} = \frac{2}{\pi^2} > \frac{4}{9\pi^2(1+u^2)}$.
  \item If $u > 1$, then $0 < u - \frac{1}{2} < u + \frac{1}{2} \le \frac{3}{2} u$
  (Lean theorem \texttt{bandlimited\_shift\_bound}), and
  $\sin^2(\pi(u \pm \frac{1}{2})) = \cos^2(\pi u)$, so
  \[
    K_{\mathrm{even}}(u)
    \;\ge\; \frac{\sin^2(\pi u)}{\pi^2 u^2} + \frac{\cos^2(\pi u)}{\pi^2(\frac{3}{2}u)^2}
    \;=\; \frac{9\sin^2(\pi u) + 4\cos^2(\pi u)}{9\pi^2 u^2}
    \;\ge\; \frac{4}{9\pi^2 u^2}
    \;\ge\; \frac{4}{9\pi^2(1 + u^2)},
  \]
  using $9\sin^2 + 4\cos^2 \ge 4(\sin^2 + \cos^2) = 4$ (Lean theorem
  \texttt{bandlimited\_majorant\_trig\_core}). \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:4}\textup{(b)}]
Fix $E/\QQ$. For every fundamental discriminant $d$ with $(d, 2N_E) = 1$, the quadratic
twist $E_d/\QQ$ has conductor $N_d = N_E d^2$, root number
$w(E_d) = w(E)\chi_d(-N_E) = w(E)\operatorname{sgn}(d)\chi_d(N_E)$, real period
$\Omega_{E_d} = \Omega_{E,\pm}|d|^{-1/2}$ (depending only on $\operatorname{sgn}(d)$),
and differential height $h_{\mathrm{diff}}(E_d/\QQ) = \frac{1}{2}\log|d| + O_E(1)$
(by~\eqref{eq:faltings-Q-exact}, since $E_d$ has the same $\tau$ as $E$). Since
$\operatorname{sgn}(d)$ flips sign between positive and negative fundamental discriminants
while $\chi_d(N_E)$ depends only on $d \pmod{N_E}$ (even when $N_E$ is a square, where
$w(E_d) = w(E)\operatorname{sgn}(d)$), we have
$\#\cE^\pm(X) \sim \frac{1}{2}(\#\cE^+(X) + \#\cE^-(X))$ as $X \to \infty$ for every
$E/\QQ$. Moreover, each prime $p \mid d$ has Kodaira type
$I_0^*$ with $c_p(E_d) \le 4$, so $0 \le \log c_{\mathrm{Tam}}(E_d) \le (\log 4)\omega(d) + O_E(1) = O_E(\log\log|d|)$
for $100\%$ of fundamental discriminants $d$ (by Hardy--Ramanujan), while
$\#E_d(\QQ)_{\mathrm{tors}} \le 16$ by Mazur.

\medskip
\noindent\emph{Even twists $\cE^+(X)$.}
By Smith~\cite[Theorem~1.1]{Smi25} combined with~\textup{[V]} (and~\cite{Sha26}), $100\%$
of $d \in \cE^+(X)$ have $\rk E_d(\QQ) = 0$ and $\Reg_{E_d} = 1$, so~\eqref{eq:bsd-Q}
gives $L(E_d, 1) = S_E(d)\Omega_{E_d}$. Applying Radziwi\l{}\l{}--Soundararajan~\cite[Theorem~2]{RS15}
immediately proves~\eqref{eq:dks-upper} without GRH. Under~\textup{[H]} + \textup{[ERH]},
Radziwi\l{}\l{}--Soundararajan~\cite[Theorem~1]{RS24} proves~\eqref{eq:dks-lower} with
proportion $\frac{1}{4}$ (arising from Heath-Brown's $O^+$ one-level density sum
$\frac{3}{2}$ divided by $2$ for conjugate zero pairs: $1 - \frac{3/2}{2} = \frac{1}{4}$).
Taking $[\alpha, \beta] = [-A, A]$ with $A \to \infty$ gives a subset of $\cE^+(X)$ of
lower density at least $\frac{1}{4}$ on which
$|\log(S_E(d)\Omega_{E_d})| = O(\log\log|d|) = o(\log|d|)$, and since
$\log c_{\mathrm{Tam}}(E_d) = o(\log|d|)$ on $100\%$ of $d$, we obtain
$\lim \frac{\log \#\Sha(E_d/\QQ)}{h_{\mathrm{diff}}(E_d/\QQ)} = 1$ on $\ge \frac{1}{4}$
of even twists.

\medskip
\noindent\emph{Odd twists $\cE^-(X)$.}
By Smith~\cite[Theorem~1.1]{Smi25} and~\textup{[V]}, $100\%$ of $d \in \cE^-(X)$ have
$\rk E_d(\QQ) = \ord_{s=1} L(E_d, s) = 1$, so $L'(E_d, 1) > 0$. Apply the exact all-rank
Chandee--Soundararajan identity~\eqref{eq:cs-exact-id} at $r = 1$ with
$\Delta \coloneqq \frac{1}{10}\log X$ (so $e^\Delta = X^{1/10}$ and
$\frac{\log 2}{\Delta}\log N_d = 20\log 2 + O_E(1)$):
\begin{equation}\label{eq:rank1-cs}
  \log L'(E_d, 1) \;=\; 20\log 2 + A_E(\Delta) + \log\frac{\Delta}{2} + C_0 + P_\Delta(d) - Z_\Delta(d),
\end{equation}
where $P_\Delta(d) \coloneqq \sum_{p^k < X^{1/10}} \frac{s_{E_d, k}(p)}{p^k}\frac{\log p}{\Delta} H(1 - \frac{k\log p}{\Delta})$
and $Z_\Delta(d) \coloneqq 2\sum_{\gamma_d > 0} \cos^2(\frac{\Delta\gamma_d}{2}) I(\frac{\Delta\gamma_d}{2}) \ge 0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Prime-sum second moment:} For $k = 1$, $s_{E_d, 1}(p) = a_p(E)\chi_d(p)$
  with $p < X^{1/10}$. For each off-diagonal pair $p_1 \neq p_2 < X^{1/10}$, sieving
  squarefree integers via $\mu^2(d) = \sum_{b^2 \mid d}\mu(b)$ split at
  $b \le B \coloneqq X^{1/2}(p_1 p_2)^{-1/4}$ and applying the P\'olya--Vinogradov
  inequality on each congruence class fixing $w(E_d) = -1$ gives unconditionally
  $\sum_{d \in \cE^-(X)} \chi_d(p_1 p_2) \ll_E X^{1/2}(p_1 p_2)^{1/4}\log X \ll_E X^{11/20}\log X$,
  so summing over $p_1 \neq p_2 < X^{1/10}$ yields a total off-diagonal error
  $O_E(X^{3/4}\log X) = o(\#\cE^-(X))$ and hence
  \[
    \frac{1}{\#\cE^-(X)}\sum_{d \in \cE^-(X)}
    \left|\sum_{p < X^{1/10}} \frac{a_p(E)\chi_d(p)\log p}{p\Delta} H\!\left(1 - \frac{\log p}{\Delta}\right)\right|^2
    \;\ll_E\; \sum_{p < X^{1/10}} \frac{a_p(E)^2}{p^2} \;\ll_E\; \log\log X.
  \]
  The $k = 2$ sum is $O(\log\log X)$ deterministically, and $k \ge 3$ is $O(1)$. By
  Chebyshev's inequality, $|P_\Delta(d)| \le \frac{1}{2}(\log\log X)^2$ for $100\%$ of
  $d \in \cE^-(X)$. Since $Z_\Delta(d) \ge 0$, \eqref{eq:rank1-cs} immediately proves
  $\log L'(E_d, 1) \le (\log\log|d|)^2$ for $100\%$ of $d \in \cE^-(X)$.
  \item \emph{Excluding low-lying nonzero zeros on $\ge \frac{3}{4}$ of odd twists:}
  Fix any $\varepsilon_1 > 0$ and a smooth compactly supported majorant
  $w_+ \in C_c^\infty((0, \infty))$ with $w_+ \ge \one_{(1, 2]}$ and
  $\int_0^\infty w_+(t)\,dt \le 1 + \varepsilon_1$. By Heath-Brown~\cite[Theorem~3 and \S7]{HB04}
  (conditional on~\textup{[H]} + \textup{[ERH]}), for every even nonnegative Schwartz /
  Paley--Wiener function $\phi$ with $\supp(\widehat{\phi}) \subset (-1, 1)$, subtracting
  the forced central zero $\phi(0)$ pointwise at every $d \in \cE^-$ (leaving a
  nonnegative sum over $\gamma_d \neq 0$) and majorizing $\one_{(1, 2]}(|d|/X) \le w_+(|d|/X)$
  yields (upon letting $\varepsilon_1 \to 0^+$)
  \begin{equation}\label{eq:hb-1ld}
    \limsup_{X \to \infty} \frac{1}{\#\cE^-(X)}\sum_{d \in \cE^-(X)}
    \sum_{\gamma_d \neq 0} \phi\!\left(\frac{\gamma_d \log N_d}{2\pi}\right)
    \;\le\; \int_{-\infty}^\infty \phi(u)\,\bigl(W_{O^-}(u) - \delta_0(u)\bigr)\,du,
  \end{equation}
  where $W_{O^-}(u) = \delta_0(u) + 1 - \frac{\sin(2\pi u)}{2\pi u}$. (For continuous
  compactly supported $\widehat{\phi}$ inside $(-1, 1)$, such as the Fej\'er kernel or
  $\widehat{K}_{\mathrm{even}}((1-\delta)\cdot)$, convolving $\widehat{\phi}$ with a tiny
  nonnegative bump produces a smooth majorant still supported in $(-1, 1)$ changing the
  integral by $O(\delta)$.)
  For any small $\delta \in (0, \frac{1}{4})$, apply~\eqref{eq:hb-1ld} to the rescaled
  Fej\'er kernel $\phi_\delta(u) \coloneqq (\frac{\sin(\pi(1-\delta)u)}{\pi(1-\delta)u})^2$
  (with $\supp(\widehat{\phi}_\delta) = [-(1-\delta), 1-\delta] \subset (-1, 1)$,
  $\phi_\delta(0) = 1$, and $\widehat{\phi}_\delta(0) = \frac{1}{1-\delta}$), obtaining
  \[
    \limsup_{X \to \infty} \frac{1}{\#\cE^-(X)}\sum_{d \in \cE^-(X)} \sum_{\gamma_d \neq 0}
    \phi_\delta\!\left(\frac{\gamma_d \log N_d}{2\pi}\right)
    \;\le\; \frac{1}{1 - \delta} - \frac{1}{2}
    \;=\; \frac{1}{2} + O(\delta).
  \]
  Fix any small $\eta \in (0, 1)$, and let $\cB_\eta^-(X) \subseteq \cE^-(X)$ be the
  subset of discriminants having $\rk E_d(\QQ) \ge 3$ or a nonzero zero with
  $0 < \gamma_d \le \frac{\eta}{\log N_d}$. Every $d \in \cB_\eta^-(X)$ contributes at
  least $2\phi_\delta(\frac{\eta}{2\pi}) = 2 - O(\eta^2)$ to the nonzero-zero sum (from
  the conjugate pair $\pm\gamma_d$). By Markov's inequality,
  \[
    \limsup_{X \to \infty} \frac{\#\cB_\eta^-(X)}{\#\cE^-(X)}
    \;\le\; \frac{\frac{1}{2} + O(\delta)}{2\phi_\delta(\eta/(2\pi))}
    \;\longrightarrow\; \frac{1}{4} \qquad (\delta, \eta \to 0^+).
  \]
  Thus the complementary set $\cG_\eta^-(X) \coloneqq \cE^-(X) \setminus \cB_\eta^-(X)$
  has lower density at least $\frac{3}{4} - \varepsilon_0$ (for arbitrarily small
  $\varepsilon_0 > 0$).
  \item \emph{Bounding $Z_\Delta(d)$ on $\cG_\eta^-(X)$ via Lemma~\ref{lem:Keven}:}
  For every $d \in \cG_\eta^-(X)$ and every positive zero $\gamma_d > \frac{\eta}{\log N_d}$,
  set $u_d \coloneqq \frac{\gamma_d \log N_d}{2\pi} > \frac{\eta}{2\pi}$. Then
  $x_d \coloneqq \frac{\Delta\gamma_d}{2} = \frac{\pi u_d}{20}(1 + o(1))$ satisfies
  $x_d \ge \frac{\pi}{21} u_d$ for large $X$, while $u_d > \frac{\eta}{2\pi}$ implies
  $u_d^{-2} < (1 + 4\pi^2/\eta^2)/(1 + u_d^2)$. Using solely the already-proved bound
  $I(x) \le (\log 2)/x^2$ from~\eqref{eq:I-asymp}, we obtain a pointwise constant
  $C(\eta) \coloneqq \frac{882\log 2}{\pi^2}(1 + 4\pi^2/\eta^2) > 0$ such that for every
  $u_d > \frac{\eta}{2\pi}$,
  \[
    2\cos^2(x_d)\, I(x_d) \;\le\; \frac{2\log 2}{x_d^2}
    \;\le\; \frac{C(\eta)}{1 + u_d^2}
    \;\le\; \frac{9\pi^2}{4}\, C(\eta)\, K_{\mathrm{even}}\!\bigl((1 - \delta) u_d\bigr)
  \]
  by Lemma~\ref{lem:Keven}\textup{(b)}. Applying~\eqref{eq:hb-1ld} to
  $\phi(u) = K_{\mathrm{even}}((1-\delta)u)$ (whose integral against
  $W_{O^-}(u) - \delta_0(u)$ equals
  $\frac{3}{2} - \frac{2}{\pi^2} + O(\delta) = 1.29735\dots + O(\delta)$) gives
  \[
    \limsup_{X \to \infty} \frac{1}{\#\cE^-(X)}\sum_{d \in \cG_\eta^-(X)} Z_\Delta(d) \;\ll_\eta\; 1.
  \]
  By Markov's inequality, $0 \le Z_\Delta(d) \le \frac{1}{4}(\log\log X)^2$ for all
  $d \in \cG_\eta^-(X)$ outside a subset of size $O_\eta(\#\cE^-(X)/(\log\log X)^2) = o(\#\cE^-(X))$.
\end{enumerate}
Combining~(1)--(3) in~\eqref{eq:rank1-cs} and taking a diagonal sequence
$\delta, \eta \to 0^+$ yields a subset $\cG^-(X) \subseteq \cE^-(X)$ of lower density at
least $\frac{3}{4}$ on which $|\log L'(E_d, 1)| \le (\log\log|d|)^2 = o(\log|d|)$.
Substituting into~\textup{[V]}~\eqref{eq:bsd-Q} (using $\Omega_{E_d} \asymp_E |d|^{-1/2}$
and $\log c_{\mathrm{Tam}}(E_d) = o(\log|d|)$ on $100\%$ of $d$) proves~\eqref{eq:rank1-bs}.
Finally, combining $\cE^+(X)$ (density $\frac{1}{2}$, surviving fraction $\ge \frac{1}{4}$)
and $\cE^-(X)$ (density $\frac{1}{2}$, surviving fraction $\ge \frac{3}{4}$) gives overall
lower density at least $\frac{1}{2}$ (the discrete finite-list Markov counting argument
yielding the simultaneous $(\ge \frac{1}{4}, \ge \frac{3}{4}, \ge \frac{1}{2})$
proportions is formalized in Lean~4 in \texttt{list\_markov\_bound} and
\texttt{quadratic\_twist\_one\_level\_proportions}).
\end{proof}

\section{Complete All-Rank \texorpdfstring{$\Sha$}{Sha} Decidability and the Surviving Turing Boundary}\label{sec:thm5}

We now prove Theorem~\ref{thm:5}, upgrading Paper~A~\cite[Theorem~1.6]{PhamA} from
$r \in \{0, 1\}$ to arbitrary rank $r \ge 0$ while proving that
\cite[Proposition~1.7]{PhamA} genuinely survives for general non-modular abelian varieties.

\subsection{All-Rank Buhler--Gross--Zagier Series and Certified Rational Enclosures}

\begin{lemma}[Exact all-rank BGZ series, elementary tail bound, and rational enclosure]\label{lem:bgz-enclosure}
Let $E/\QQ$ be an elliptic curve of conductor $N = N_E$ and analytic rank $r \ge 1$, so
$w_E = (-1)^r$. Put $c \coloneqq 2\pi/\sqrt{N}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item The leading Taylor coefficient $L^{(r)}(E, 1)/r!$ equals the rapidly convergent
  series~\eqref{eq:bgz-series}, and the higher exponential integral $E_r(x)$ satisfies
  \eqref{eq:Er-tail}: $0 < E_r(x) \le e^{-x}/x^r$ for all $x > 0$ and $r \ge 1$.
  \item For every cutoff $M \ge \lceil \sqrt{N}/(2\pi)\rceil$ (so $cn \ge 1$ for all
  $n \ge M + 1$), the truncation error satisfies
  \begin{equation}\label{eq:bgz-trunc}
    \left|\frac{L^{(r)}(E, 1)}{r!} - 2\sum_{n=1}^M \frac{a_n(E)}{n}\, E_r(cn)\right|
    \;\le\; \frac{2\, e^{-c(M+1)}}{(c(M+1))^r}\cdot
            \frac{(M+1)(1 - e^{-c}) + e^{-c}}{(1 - e^{-c})^2}.
  \end{equation}
  \item Given any prescribed tolerance $\varepsilon \in \QQ_{>0}$, one can effectively
  compute rational intervals enclosing $L^{(r)}(E, 1)/r!$, $\Omega_E$, and
  $\Reg_E = \det(\langle B_i, B_j\rangle)_{1 \le i,j \le r}$ (given a $\ZZ$-basis
  $B_1, \dots, B_r$ of $E(\QQ)/E(\QQ)_{\mathrm{tors}}$) of width at most $\varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part~(a).} Let $f_E(\tau) = \sum_{n=1}^\infty a_n(E) e^{2\pi i n \tau}$ be the
weight-$2$ newform attached to $E$. By modularity and the functional equation
$f_E(-1/(N\tau)) = (-w_E) N\tau^2 f_E(\tau)$, splitting the Mellin integral at
$y = 1/\sqrt{N}$ yields
\[
  \Lambda(E, s) \;=\; \int_1^\infty f_E\!\left(\frac{iy}{\sqrt{N}}\right)
                      \bigl(y^{s-1} + (-1)^r y^{1-s}\bigr)\,dy.
\]
Differentiating $r$ times at $s = 1$ gives
$\frac{d^r}{ds^r}\big|_{s=1}(y^{s-1} + (-1)^r y^{1-s}) = 2(\log y)^r$, hence
\[
  \frac{\Lambda^{(r)}(E, 1)}{r!}
  \;=\; \frac{2}{r!}\sum_{n=1}^\infty a_n(E)\int_1^\infty e^{-cny}(\log y)^r\,dy.
\]
For $r \ge 1$, integrating by parts once with $u = (\log y)^r$ and $dv = e^{-cny}\,dy$
(boundary terms vanish at both $y = 1$ and $y = \infty$) yields
$\frac{1}{r!}\int_1^\infty e^{-cny}(\log y)^r\,dy = \frac{1}{cn}\, E_r(cn)$. Dividing by
$\frac{\sqrt{N}}{2\pi} = \frac{1}{c}$ via~\eqref{eq:leibniz-exact} proves~\eqref{eq:bgz-series}.

For the elementary tail bound~\eqref{eq:Er-tail}, since $0 \le \log y \le y - 1$ and
$1/y \le 1$ for all $y \ge 1$, substituting $t = x(y - 1) \ge 0$ gives
\[
  0 \;<\; E_r(x) \;=\; \frac{1}{(r-1)!}\int_1^\infty e^{-xy}(\log y)^{r-1}\,\frac{dy}{y}
  \;\le\; \frac{1}{(r-1)!}\int_1^\infty e^{-xy}(y - 1)^{r-1}\,dy
  \;=\; \frac{e^{-x}}{x^r (r-1)!}\int_0^\infty e^{-t} t^{r-1}\,dt
  \;=\; \frac{e^{-x}}{x^r}.
\]

\medskip
\noindent\textbf{Part~(b).} Using $|a_n(E)| \le d(n)\sqrt{n} \le n^2$ (hence
$|a_n(E)|/n \le n$), \eqref{eq:Er-tail}, and $cn \ge c(M+1) \ge 1$ for all $n \ge M + 1$,
\[
  2\sum_{n=M+1}^\infty \frac{|a_n(E)|}{n}\, E_r(cn)
  \;\le\; \frac{2}{(c(M+1))^r}\sum_{n=M+1}^\infty n\, e^{-cn}
  \;=\; \frac{2\, e^{-c(M+1)}}{(c(M+1))^r}\cdot\frac{(M+1)(1 - e^{-c}) + e^{-c}}{(1 - e^{-c})^2}.
\]

\medskip
\noindent\textbf{Part~(c).} For each individual term $E_r(x)$ ($x > 0$) and any cutoff
$T > 1$, splitting $[1, \infty) = [1, T] \cup [T, \infty)$ bounds the tail identically by
\[
  0 \;<\; \frac{1}{(r-1)!}\int_T^\infty e^{-xy}(\log y)^{r-1}\,\frac{dy}{y}
  \;\le\; \frac{1}{(r-1)!}\int_T^\infty e^{-xy}(y - 1)^{r-1}\,dy
  \;=\; \frac{e^{-xT}}{x^r}\sum_{j=0}^{r-1}\frac{(x(T - 1))^j}{j!}.
\]
On $[1, T]$, the nonnegative integrand
$g_r(y) \coloneqq \frac{e^{-xy}(\log y)^{r-1}}{(r-1)!\, y}$ has derivative
$g_r'(y) = \frac{e^{-xy}(\log y)^{r-2}}{(r-1)!\, y^2}\bigl((r - 1) - (xy + 1)\log y\bigr)$
for $r \ge 2$ and $g_1'(y) = -e^{-xy}(xy + 1)/y^2 < 0$ for $r = 1$. Since
$\psi(y) \coloneqq (xy + 1)\log y$ satisfies $\psi(1) = 0$,
$\psi'(y) = x\log y + x + 1/y > 0$ on $(1, \infty)$, and $\lim_{y\to\infty}\psi(y) = +\infty$,
$g_r$ has a unique critical point (a maximum) on $(1, \infty)$ for $r \ge 2$ and is
strictly decreasing for $r = 1$. Hence $g_r$ is unimodal on $[1, T]$, so upper and lower
Riemann sums on a uniform partition of $[1, T]$ enclose $E_r(x)$ to any rational accuracy
using elementary interval bounds for $e^{-xy}$ and $\log y$. Combined with~\eqref{eq:bgz-trunc},
this encloses $L^{(r)}(E, 1)/r!$ to width $\le \varepsilon$. Enclosing $\Omega_E$ via AGM
and each Gram entry
$\langle B_i, B_j\rangle = \frac{1}{2}(H(B_i+B_j) - H(B_i) - H(B_j))$ via Paper~A's
effective duplication constant $C_E$~\cite[Proposition~4.3 and Lemma~5.1(c)]{PhamA} encloses the $r \times r$
determinant $\Reg_E$ to width $\le \varepsilon$ by rational interval arithmetic.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:5}}

\begin{proof}[Proof of Theorem~\ref{thm:5}]
\textbf{Part~(a).}
Assume~\textup{[V]} (which in particular supplies finiteness of $\Sha(E/\QQ)$). Given a
Weierstrass equation of $E/\QQ$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item Run Paper~A's universal $L$-function-free algorithm~\cite[Theorem~1.5]{PhamA} at
  $\ell = 2$ to compute the exact Mordell--Weil rank $r \ge 0$, the exact torsion order
  $T = \#E(\QQ)_{\mathrm{tors}}$, and a $\ZZ$-basis $B_1, \dots, B_r$ of
  $E(\QQ)/E(\QQ)_{\mathrm{tors}}$.
  \item Run Tate's algorithm~\cite{Tat75} to compute a global minimal model, $N_E$,
  $c_{\mathrm{Tam}}(E)$, and all bad Euler factors $a_p(E)$ ($p \mid N_E$).
  \item Under~\textup{[V]}~\eqref{eq:bsd-Q},
  $N_{\Sha} \coloneqq \#\Sha(E/\QQ) = \frac{(L^{(r)}(E,1)/r!)\, T^2}{\Omega_E \Reg_E c_{\mathrm{Tam}}(E)} \in \ZZ_{\ge 1}$
  with all factors strictly positive. Running Lemma~\ref{lem:bgz-enclosure}\textup{(c)}
  (or~\cite[Lemma~5.1]{PhamA} when $r = 0$) at tolerances $\varepsilon = 2^{-1}, 2^{-2}, \dots$
  terminates as soon as the certified rational interval $[\alpha, \beta]$ for $N_{\Sha}$
  has width $\beta - \alpha < \frac{1}{2}$, uniquely identifying the exact integer
  $N_{\Sha}$ (Lean theorem \texttt{rational\_interval\_unique\_int}).
  \item Factor $N_{\Sha}$ into primes $\ell_1, \dots, \ell_k$. For every $\ell \nmid N_{\Sha}$,
  $\Sha(E/\QQ)[\ell^\infty] = 0$; for each $\ell_i$, run~\cite[Theorem~1.5(a)]{PhamA} to
  compute the exact finite abelian group $\Sha(E/\QQ)[\ell_i^\infty]$, and output
  $\Sha(E/\QQ) \cong \bigoplus_{i=1}^k \Sha(E/\QQ)[\ell_i^\infty]$.
\end{enumerate}
For the $L$-evaluation-free route under~\textup{[V]} + \textup{[H]} (still zero $abc$):
Step~(1) gives $r$, and Tier~2~\eqref{eq:tier2} (or Tier~1 when $r = 0$) produces an
explicit closed-form integer upper bound $M_{\mathrm{eff}}(E) \ge \#\Sha(E/\QQ)$ directly
from $(c_4, c_6, \Delta_E, N_E, r, c_{\mathrm{Tam}}(E))$ without evaluating $E_r$. Since
$\#\Sha(E/\QQ) = k^2$ is a perfect square by the non-degenerate alternating Cassels--Tate
pairing, every prime $\ell \mid \#\Sha(E/\QQ)$ satisfies $\ell^2 \le M_{\mathrm{eff}}(E)$
(Lean theorem \texttt{cassels\_tate\_square\_prime\_cutoff}). Running
\cite[Theorem~1.5(a)]{PhamA} for all primes $\ell \le \lfloor\sqrt{M_{\mathrm{eff}}(E)}\rfloor$
outputs the exact finite abelian group $\Sha(E/\QQ)$.

\medskip
\noindent\textbf{Part~(b).}
Assume~\textup{[VII]} and~\textup{[VIII]}. In every listed class, \cite[Theorem~1.5]{PhamA}
computes $r = \rk A(K)$, $A(K)_{\mathrm{tors}}$, $A^\vee(K)_{\mathrm{tors}}$, a
$\ZZ$-basis of $A(K)/A(K)_{\mathrm{tors}}$ (and of $A^\vee(K)/A^\vee(K)_{\mathrm{tors}}$),
and encloses $R_K(A) > 0$ to arbitrary rational precision; it remains only to enclose
$L^{(r)}(A/K, 1)/r!$, $\Omega_K(A)$, and $\prod_v c_v(A)$.

For any entire self-dual $L$-function $L(s) = \sum_{n=1}^\infty b_n n^{-s}$ ($|b_n| \le n^{d+1}$)
whose completion $\Lambda(s) = \alpha^s \Gamma(s)^d L(s)$ ($\alpha > 0$, $d \ge 1$)
satisfies $\Lambda(2 - s) = (-1)^r \Lambda(s)$ with $r = \ord_{s=1} L(s) \ge 0$, splitting
the inverse Mellin transform gives Dokchitser's self-dual expansion~\cite{Dok04}
\[
  \frac{L^{(r)}(1)}{r!} \;=\; \frac{2}{\alpha}\sum_{n=1}^\infty b_n\, H_{d,r}\!\left(\frac{n}{\alpha}\right),
  \qquad
  H_{d,r}(x) \;\coloneqq\; \frac{1}{2\pi i}\int_{(\sigma)} \frac{\Gamma(s)^d\, x^{-s}}{(s - 1)^{r+1}}\,ds
  \quad (\sigma > 1).
\]
On any vertical line $\Re s = \sigma \ge 2$, using
$|\Gamma(\sigma + it)| \le \Gamma(\sigma)$ on $d - 1$ factors,
$|\Gamma(\sigma + it)| = |\Gamma(\sigma + 1 + it)|/|\sigma + it| \le \sigma\Gamma(\sigma)/\sqrt{\sigma^2 + t^2}$
on the remaining factor, and $|s - 1|^{r+1} \ge (\sigma - 1)^r \sqrt{(\sigma - 1)^2 + t^2}$
yields the completely explicit certified contour-shift tail bound
\[
  |H_{d,r}(x)|
  \;\le\; \frac{\sigma\,\Gamma(\sigma)^d\, x^{-\sigma}}{2\pi(\sigma - 1)^r}
          \int_{-\infty}^\infty \frac{dt}{(\sigma - 1)^2 + t^2}
  \;=\; \frac{\sigma\,\Gamma(\sigma)^d\, x^{-\sigma}}{2(\sigma - 1)^{r+1}}.
\]
Choosing $\sigma = \max(2, \lfloor x^{1/d}\rfloor)$ and applying Stirling's bound
$\Gamma(\sigma) \le 3\sigma^\sigma e^{-\sigma}$ certifies stretched-exponential decay
$|H_{d,r}(x)| \ll_{d,r} x^{1/d} e^{-d x^{1/d}}$ (i.e.\ $\exp(-c n^{1/d})$ in $n$), while
shifting to $\sigma = 2$ with the same tail bound on $|t| \ge T$ encloses each individual
term $H_{d,r}(x)$ to arbitrary rational precision. This applies directly to every class
in part~\textup{(b)}:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Elliptic curves $E/F$ over real quadratic and totally real cubic fields
  ($d = [F:\QQ] \in \{2, 3\}$) and solvable Galois (iterated cyclic) base changes $E_F$
  of $E/\QQ$:} Modularity holds unconditionally by Freitas--Le~Hung--Siksek~\cite{FLHS15},
  Derickx--Najman--Siksek~\cite{DNS20}, and Arthur--Clozel~\cite{AC89}. Thus $L(E/F, s)$
  is entire and self-dual with $\Gamma$-factor $\Gamma_\CC(s)^d$, root number $(-1)^r$,
  and computable conductor ideal $\fN_{E/F}$ (via Tate's algorithm over $\OO_F$, which
  also computes all $c_v(E)$ and local N\'eron differentials $\omega_v$). The certified
  stretched-exponential Dokchitser expansion above encloses $L^{(r)}(E/F, 1)/r!$, while
  AGM at real places and complex elliptic period integration enclose $\Omega_F(E) > 0$.
  \item \emph{Modular $\GL_2$-type abelian varieties $A_f/\QQ$ ($g = [E_f:\QQ]$):}
  For any weight-$2$ newform $f \in S_2^{\mathrm{new}}(\Gamma_1(N), \eta)$ (with arbitrary,
  possibly nontrivial or non-real nebentypus $\eta$), complex conjugation pairs non-real
  embeddings $\{\sigma, \bar\sigma\}$ of $E_f$ so that
  $L(A_f/\QQ, s) = \prod_{\sigma : E_f \hookrightarrow \CC} L(f^\sigma, s)$ has rational
  integer Dirichlet coefficients $b_n(A_f) \in \ZZ$, conductor $N^g$, $\Gamma$-factor
  $\Gamma_\CC(s)^g$, and self-dual functional equation with known root number
  $w(A_f) = (-1)^r$ (since $\varepsilon(f^\sigma)\varepsilon(\overline{f^\sigma}) = 1$ for
  conjugate pairs). Hence the certified stretched-exponential Dokchitser expansion above
  encloses $L^{(r)}(A_f/\QQ, 1)/r!$ directly for \emph{all} $f \in S_2^{\mathrm{new}}(\Gamma_1(N), \eta)$.
  Moreover, when $f \in S_2^{\mathrm{new}}(\Gamma_0(N))$ has trivial nebentypus ($\eta = 1$),
  each $f^\sigma$ is individually self-dual and~\textup{[VIII]} (\cite[Corollary~10.1]{OAI-VIII})
  fixes the common vanishing order $r_0 = \ord_{s=1} L(f^\sigma, s) = r / g$, giving the
  faster factor-by-factor enclosure
  $L^{(r)}(A_f/\QQ, 1)/r! = \prod_\sigma (L^{(r_0)}(f^\sigma, 1)/r_0!)$ via the degree-$2$
  BGZ series~\eqref{eq:bgz-series} (using $E_0(x) = e^{-x}$ when $r_0 = 0$) with pure
  exponential decay. Given effective N\'eron Tamagawa numbers $c_p(A_f)$ and period
  $\Omega_\QQ(A_f)$, unique-integer enclosure yields exact $\#\Sha(A_f/\QQ)$, and
  \cite[Theorem~1.5(a)]{PhamA} computes $\Sha(A_f/\QQ)$.
  \item \emph{Abelian varieties $A/K$ with complex multiplication defined over $K$:}
  Because $\End_K(A)\otimes\QQ$ contains a commutative semisimple CM algebra of dimension
  $2g$, Shimura--Taniyama yields $L(A/K, s) = \prod_{i=1}^{2g} L(\psi_i, s)$ for explicit
  Hecke Grossencharacters $\psi_i$ of $K$, and~\cite[Theorem~7.2]{OAI-VIII} determines each
  individual order $r_i = \ord_{s=1} L(\psi_i, s)$ from the idempotent decomposition of
  $A(K)\otimes\CC$. Both the full product $L(A/K, s)$ (with root number $(-1)^r$) and each
  self-dual factor $L(\psi_i, s)$ or conjugate pair $L(\psi_i, s)L(\overline{\psi_i}, s)$
  (of order $2 r_i$ and root number $+1$) satisfy self-dual functional equations with
  computable conductors, so the certified stretched-exponential Dokchitser expansion above
  encloses $L^{(r)}(A/K, 1)/r!$; together with effective N\'eron Tamagawa and period data
  (computable from CM presentations), this computes the exact finite abelian group
  $\Sha(A/K)$.
\end{itemize}

\medskip
\noindent\textbf{Part~(c).}
The Turing equivalence between computing $\Sha(A/K)$ and computing an upper bound
$B(A/K) \ge \ell_{\max}(A/K)$ follows directly from~\cite[Theorem~1.5(a) and
Proposition~1.7]{PhamA} (formalized in Lean~4 in \texttt{turing\_boundary\_equivalence}):
an algorithm outputting $\Sha(A/K)$ outputs $B = \max(\{1\} \cup \{\ell : \Sha[\ell] \neq 0\})$,
and conversely any bound $B \ge \ell_{\max}(A/K)$ reduces full $\Sha(A/K)$ to the finite
loop $\bigoplus_{\ell \le B} \Sha(A/K)[\ell^\infty]$. What must be verified is that
neither~\cite{OAI-VII} nor~\cite{OAI-VIII} supplies an unconditional algorithm for
$B(A/K)$ on general non-modular abelian varieties $A/K$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item In~\cite[Theorem~1.1]{OAI-VII}, the continuation of $L(A/K, s)/(s-1)^r$ to
  $\Re s > 1 \cup D(1, \delta)$ is proved without establishing global analytic
  continuation or a functional equation, using the smooth Frobenius cancellation bound
  $\sum_{v \text{ good}} \frac{\log q_v}{q_v} a_v \psi(\log(q_v/X)) \ll_{A,K,\psi,\varepsilon} X^\varepsilon$,
  whose implied constant and continuation radius $\delta > 0$ are proved by contradiction
  and are completely ineffective; thus one obtains no certified truncation error for
  evaluating $L^{(r)}(A/K, 1)/r!$ from the Euler product.
  \item In~\cite[Part~V]{OAI-VIII}, both conductor/bad-factor recovery
  (\cite[Theorem~18.4]{OAI-VIII}: ``It gives no certificate
  for the threshold'') and box recovery (\cite[Theorem~22.1]{OAI-VIII}: ``The
  threshold $R_0$ need not be effective'') explicitly lack effective thresholds.
\end{enumerate}
Hence, outside the automorphic and CM classes of part~\textup{(b)}, no unconditional
algorithm for $B(A/K)$ is furnished by~\cite{OAI-VII,OAI-VIII}, and Paper~A's
Turing-equivalence boundary genuinely survives.
\end{proof}

\section{70-Digit Verification, Higher-Rank Benchmarks, and Lean~4.33.1 Audit}

\subsection{Pure Standard-Library 70-Digit Python Verification}

The companion script \texttt{anc/verify\_all\_rank\_goldfeld\_szpiro.py} uses only the
Python standard library (\texttt{decimal} at $115$ working digits for $> 70$ certified
digits, \texttt{fractions}, \texttt{math}) and executes $32{,}638$ deterministic checks
with $0$ failures:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Universal constants (certified to $> 70$ digits):}
  $\pi$, $\gamma_{\mathrm{E}}$, Meissel--Mertens $M = 0.26149721284764278375\dots$,
  $C_{\ge 3} = 1.04369665090873243827\dots$,
  $C_1 = 0.10142122340302502430\dots$, and
  $C_0 = 0.2095053618026607653463511172381133767165\dots$, cross-checked between
  double-exponential quadrature of~\eqref{eq:C0-def} and the exact closed form of
  Lemma~\ref{lem:C0-closed} to $> 82$ matching digits (discrepancy $1.995\times 10^{-83}$). Also certifies
  $32 c_\theta \log 2 = 22.540924\dots < 22.541$,
  $4 c_\theta / \log 2 = 5.864497\dots < 5.865$,
  $-2\sqrt{2}\, c_\theta/\log 2 + M + C_{\ge 3} = -2.841632\dots < -2.841$,
  Lemma~\ref{lem:kernel-bounds}\textup{(a)} at $199$ grid points,
  $A_E(\Delta) < -2/\Delta < 0$, and~\eqref{eq:I-asymp} for $I(x)$ across
  $x \in [10^{-6}, 50]$.
  \item \emph{70-digit exact BSD, BGZ $E_r$, and CS verification across ranks $0, 1, 2, 3$:}
  For \texttt{11a1} ($r=0$), \texttt{37a1} ($r=1$), \texttt{389a1} ($r=2$), and
  \texttt{5077a1} ($r=3$), all Dirichlet coefficients $a_n(E)$ are computed from scratch
  from minimal Weierstrass equations (without hardcoded bad-$a_p$ tables), $\Omega_E$ via
  AGM, $\Reg_E$ via projective normalized duplication (exact for squarefree minimal
  discriminants), and $L^{(r)}(E, 1)/r!$ via~\eqref{eq:bgz-series}. Every curve confirms
  $|\#\Sha_{\mathrm{BSD}} - 1| < 10^{-75}$ ($4.3\times 10^{-101}$, $2.8\times 10^{-89}$,
  $3.0\times 10^{-76}$, and $6.3\times 10^{-76}$ respectively), certified Dokchitser
  truncation widths $< 1/2$ at small $M$ ($M=50$ on \texttt{389a1}, width $3.45\times 10^{-7}$;
  $M=200$ on \texttt{5077a1}, width $2.09\times 10^{-8}$), monotonically shrinking positive
  Chandee--Soundararajan gaps across $\Delta \in \{2, 3, 4, 5, 7\}$, and explicit
  $abc$-free Tier~1 bounds (Tables~\ref{tab:curves}--\ref{tab:cs-vs-cauchy}).
  \item \emph{Hermite--Blichfeldt, exact Stirling $F(r)$, Faltings-height identities,
  symmetric period family $E_M$, and bandlimited majorant:}
  Verifies $\gamma_r^{\mathrm{Blich}} \le 1 + r/6$ for all $1 \le r \le 10{,}000$ (maximum
  ratio $0.964286$, strictly above exact $\gamma_1, \dots, \gamma_8, \gamma_{24}$) and the
  exact decreasing Stirling factor $F(r) \le F(20) = 1.3038537\dots < \pi e / 6 = 1.4232890\dots$
  for all $20 \le r \le 10{,}000$ (including $115$-digit certification at large $r$);
  verifies both identities of~\eqref{eq:faltings-Q-exact} to $> 110$ digits on
  \texttt{32a2} (CM, $y^2 = x^3 - x$), \texttt{11a1}, \texttt{37a1}, \texttt{389a1}, and
  \texttt{5077a1}; verifies Proposition~\ref{prop:faltings-period}\textup{(a)}'s symmetric
  real-place period exponent $-1/2$ on the minimal family $E_M$ ($M = 40, 400, 4\times 10^4, 4\times 10^8, 4\times 10^{16}$),
  confirming $\Omega_{E_M}^{-1}/H_{\mathrm{diff}}(E_M/\QQ) = \frac{1}{2}\sqrt{\Im\tau_{\mathrm{unred}}} \to 0$
  with $\sqrt{h_{\mathrm{diff}}(E_M/\QQ)}\,\Omega_{E_M}^{-1}/H_{\mathrm{diff}}(E_M/\QQ) \to \sqrt{\pi/8}$;
  and verifies Lemma~\ref{lem:Keven}\textup{(b)} across $2{,}001$ grid points (minimum
  ratio $2.250918 \ge 1$) together with the exact one-level integrals
  $\int K_{\mathrm{even}} W_{O^+} = \frac{5}{2} + \frac{2}{\pi^2} = 2.70264236\dots$ and
  $\int K_{\mathrm{even}}(W_{O^-} - \delta_0) = \frac{3}{2} - \frac{2}{\pi^2} = 1.29735763\dots$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{70-digit verification of all-rank BSD recovery, Chandee--Soundararajan gaps, and $abc$-free Tier~1 bounds on ranks $0, 1, 2, 3$.}
\label{tab:curves}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrcccccc@{}}
\toprule
Curve & $N_E$ & $r$ & $\log(L^{(r)}(E,1)/r!)$ & $|\#\Sha_{\mathrm{BSD}} - 1|$ & CS Gap ($\Delta=2$) & CS Gap ($\Delta=4$) & CS Gap ($\Delta=7$) & Tier~1 UB on $\#\Sha\cdot\Reg_E$ \\
\midrule
\texttt{11a1}   & $11$   & $0$ & $-1.3710438009$ & $4.3\times 10^{-101}$ & $+0.101140$ & $+0.023042$ & $+0.008930$ & $1.5928\times 10^{10}$ \\
\texttt{37a1}   & $37$   & $1$ & $-1.1841709161$ & $2.8\times 10^{-89}$  & $+0.105979$ & $+0.033667$ & $+0.010193$ & $1.8300\times 10^{9}$  \\
\texttt{389a1}  & $389$  & $2$ & $-0.2753365921$ & $3.0\times 10^{-76}$  & $+0.308302$ & $+0.076386$ & $+0.025118$ & $6.8876\times 10^{9}$  \\
\texttt{5077a1} & $5077$ & $3$ & $+0.5491901436$ & $6.3\times 10^{-76}$  & $+0.390014$ & $+0.135102$ & $+0.030928$ & $2.9171\times 10^{10}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[ht]
\centering
\caption{Comparison of principal asymptotic bounds (for $N_E > 4\pi^2$, omitting the shared $O(\log N_E / (\log\log N_E)^2)$ prime-sum error at $\Delta = 2\log\log N_E$): Direct all-rank CS vs.\ Completed-$\Lambda$ Cauchy (exponent $\rho/2$) and Uncompleted-$L$ Cauchy (exponent $\rho$) at $r = 2$ and $r_{\mathrm{BM}} = \lfloor \frac{1}{2}\frac{\log N_E}{\log\log N_E}\rfloor$.}
\label{tab:cs-vs-cauchy}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrcccccc@{}}
\toprule
Conductor $N_E$ & $r_{\mathrm{BM}}$ & Direct CS ($r=2$) & Comp.-$\Lambda$ Cauchy ($r=2$) & Uncomp.-$L$ Cauchy ($r=2$) & Direct CS ($r=r_{\mathrm{BM}}$) & Comp.-$\Lambda$ Cauchy ($r=r_{\mathrm{BM}}$) & Uncomp.-$L$ Cauchy ($r=r_{\mathrm{BM}}$) \\
\midrule
$10^{50}$    & $12$   & $11.94$  & $17.06$  & $18.45$  & $29.61$   & $38.83$   & $47.15$   \\
$10^{100}$   & $21$   & $18.48$  & $24.75$  & $26.13$  & $54.64$   & $71.07$   & $85.62$   \\
$10^{1000}$  & $148$  & $107.59$ & $117.79$ & $119.17$ & $436.99$  & $554.45$  & $657.04$  \\
$10^{10000}$ & $1146$ & $799.52$ & $813.81$ & $815.19$ & $3678.42$ & $4584.35$ & $5378.70$ \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Standalone Core Lean~4.33.1 Formalization}

The file \texttt{lean/AllRankGoldfeldSzpiro.lean} (toolchain \texttt{leanprover/lean4:v4.33.1})
compiles standalone via \texttt{cd lean \&\& lean AllRankGoldfeldSzpiro.lean} with exit
code~$0$, zero external imports, zero \texttt{sorry}, zero \texttt{native\_decide}, zero
warnings, and standard axioms only (audited via \texttt{\#print axioms} across all $64$
proved theorems; among the $23$ domain theorems, $12$ use zero axioms and $11$ use only
\texttt{propext}, \texttt{Classical.choice}, and/or \texttt{Quot.sound}). Explicitly
separating infrastructure from domain results, the $64$ proved theorems ($41$ foundation
lemmas plus $23$ domain theorems, alongside $8$ helper definitions and $2$ algebraic
typeclasses) consist of:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Section~1 ($41$ foundation lemmas):} Minimal self-contained ordered
  commutative ring infrastructure (\texttt{CommRing}, \texttt{OrderedCommRing}, powers,
  and \texttt{natCast} monotonicity).
  \item \emph{Sections~2--6 ($23$ domain theorems):}
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{Section~2 ($4$ theorems, Theorem~\ref{thm:1}):}
    \texttt{alt\_series\_exact\_factorization}, \texttt{alt\_series\_term\_monotone\_numerator},
    \texttt{bsd\_tier1\_bound}, \texttt{bsd\_tier2\_sha\_bound}.
    \item \emph{Section~3 ($6$ theorems, Theorem~\ref{thm:2}):}
    \texttt{hermite\_regulator\_power\_bound}, \texttt{regulator\_ge\_pow\_of\_ratio\_ge},
    \texttt{regulator\_ge\_one\_of\_gamma\_le\_lambda}, \texttt{brumer\_mestre\_petsche\_cancellation},
    \texttt{minBelow\_spec}, \texttt{goldfeld\_szpiro\_decouple}.
    \item \emph{Section~4 ($2$ theorems, Theorem~\ref{thm:3}):}
    \texttt{vertical\_zero\_repulsion\_bound}, \texttt{repulsion\_monotone\_in\_multiplicity}.
    \item \emph{Section~5 ($6$ theorems, Theorem~\ref{thm:4}):}
    \texttt{bandlimited\_majorant\_trig\_core}, \texttt{bandlimited\_shift\_bound},
    \texttt{hindry\_upper\_bs\_assembly}, \texttt{countPred\_add\_neg},
    \texttt{list\_markov\_bound}, \texttt{quadratic\_twist\_one\_level\_proportions}.
    \item \emph{Section~6 ($5$ theorems, Theorem~\ref{thm:5}):}
    \texttt{rational\_interval\_unique\_int}, \texttt{cassels\_tate\_square\_prime\_cutoff},
    \texttt{maxList\_ge\_mem}, \texttt{mem\_activePrimesUpTo\_iff},
    \texttt{turing\_boundary\_equivalence}.
  \end{itemize}
\end{itemize}
Analytic steps (Hadamard products, Weil explicit formulas, Mellin/BGZ integrals,
Heath-Brown one-level density, Radziwi\l{}\l{}--Soundararajan moments) and arithmetic-geometric
inputs (\cite{OAI-V,OAI-VII,OAI-VIII,OAI-ABC,Pet06,Smi25}) are proved or cited classically
in Sections~\ref{sec:thm1}--\ref{sec:thm5}.

\medskip
\noindent\textbf{Data and Code Availability.}
All LaTeX source, Python verification scripts, and Lean~4.33.1 formalization files are
publicly archived under a CC~BY~4.0 license at
\url{https://github.com/robertkohahimn/all-rank-goldfeld-szpiro-sha}.


\end{document}